\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,headheight=14pt,
  headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,tikz,fancyhdr}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{1E465D}
\definecolor{teal}{HTML}{217C80}
\definecolor{ocher}{HTML}{CB863A}
\hypersetup{pdfauthor={Thomas Hales and Lark Song},pdftitle={A counterexample to Sullivan's conjecture on minimal surfaces},
  pdfkeywords={Kelvin problem, 24-cell, Voronoi partitions, Plateau laws, periodic foams},
  linkcolor=ink,citecolor=ink,urlcolor=ink}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\mb}[1]{\mathbf{#1}}
\newcommand{\one}{\mb1}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\Mset}{\mathsf M}
\newcommand{\Xset}{\mathsf X}
\newcommand{\Gz}{G_{\mb0}}
\newcommand{\nv}{\boldsymbol\nu}
\newcommand{\etav}{\boldsymbol\eta}
\newcommand{\xv}{\boldsymbol\xi}
\newcommand{\aend}{a_{\mathrm{end}}}
\newcommand{\aobl}{a_{\mathrm{obl}}}
\newcommand{\anew}{a_{\mathrm{new}}}
\newcommand{\apr}{a_{\mathrm{pr}}}
\newcommand{\dA}{\,d\mathcal H^3}
\newcommand{\dd}{\,d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.12em #1}}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Fix}{Fix}

\title{\bfseries\LARGE A counterexample to Sullivan's conjecture\\[2pt] on minimal surfaces}
\author{Thomas Hales \and Lark Song}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}
\begin{abstract}
We disprove Sullivan's conjecture that the regular \(24\)-cell
honeycomb minimizes interface area among partitions of \(\R^4\)
into regions of unit volume. Sliding columns of dominoes gives the
sites of a periodic Voronoi tiling by congruent convex cells.
Each cell has perimeter \(1+7\sqrt6/3\), strictly less than
\(2^{11/4}\) for the regular \(24\)-cell. A smooth deformation
preserving all symmetries decreases the perimeter further.
We express the perimeter of an equivariant deformation in terms of
one film with moving boundary. A piecewise affine deformation of
the tiling gives a rigorous upper bound of \(6.704675\).
Perimeter attains a minimum on the \(L^1\) closure of the
deformed chambers. Every minimizer there retains contact with
all \(26\) original neighbors.
\end{abstract}

\section{The Kelvin problem in four dimensions}\label{sec:intro}

In 1887 William Thomson (Lord Kelvin) \cite{Kelvin} asked how to
divide space into regions of equal volume with the least possible
area of interface. He proposed congruent cells in the shape of a
truncated octahedron with slightly curved faces. More than a century
later, Weaire and Phelan \cite{WP} found a partition with two kinds
of cells and less area.

In four dimensions there is a particularly attractive candidate.
The regular \(24\)-cell tiles space, and its flat facets already
meet at the angles required for equilibrium. Morgan
\cite[\S15.11]{Morgan} records a conjecture communicated to him by
John M.~Sullivan in 1999 that this honeycomb minimizes interface
area among partitions of \(\R^4\) into regions of unit volume.

We give a counterexample using congruent convex cells. For a
polytope \(C\) in \(\R^4\), its \emph{perimeter} \(P(C)\) is the
sum of the three-dimensional volumes of its facets. In a periodic
tiling by congruent copies of \(C\), each of volume one, the
interface area per unit four-volume is \(P(C)/2\), since each
interface is counted twice.

\begin{theorem}\label{thm:main}
There is a periodic, face-to-face Voronoi tiling of \(\R^4\) by
congruent convex polytopes \(C\) of volume one, each with \(26\)
facets. Its perimeter per cell satisfies
\begin{equation}\label{eq:main}
 P(C)=1+\frac{7\sqrt6}{3}=6.71547606649\ldots
       < 2^{11/4}=6.72717132202\ldots=P_{24},
\end{equation}
where \(P_{24}\) is the perimeter of the regular \(24\)-cell of volume one.
\end{theorem}

We call the new tiling \emph{Jenga}. Its advantage of about
\(0.174\%\) follows from computing the area of a single pentagon.
Sections~\ref{sec:domino} and~\ref{sec:cell} give the construction
and the proof.

The Jenga cells occur in different orientations. A Jenga cell
cannot tile by translations alone, since it lacks the central
symmetry required of a convex translational tile \cite{Venkov}.
Novaga and Song \cite{NS} prove that the regular
\(24\)-cell minimizes perimeter among four-dimensional convex
translational tiles of fixed volume. Cesaroni and Novaga
\cite[\S5.2]{CN} consider fixed inradius and changes confined to
sufficiently small balls.

How much further can one reduce the perimeter? At some junctions
the facets meet at angles different from 120 degrees. Moving
one such junction and all its symmetric copies decreases the area.
We study this minimization problem among deformations preserving
the symmetries of the Jenga tiling. A bound on the distortion gives
existence. We can also minimize over all limits in volume of
deformed chambers. Every minimizer in this larger class gives a
stationary partition. Each pair of original neighbors still
shares an interface of positive area, although new contacts may
form and the pattern of junctions may change
(Section~\ref{sec:exist}).

Sections~\ref{sec:laws} and~\ref{sec:film} derive the angle laws
and reduce the perimeter calculation to one of the curved films.
Section~\ref{sec:numeric} gives rigorous bounds on the infimum over
deformations and compares two numerical minimizations.

\paragraph{Notation.}
Bold lowercase letters denote column vectors. We write \(\mb e_i\)
for the \(i\)th standard basis vector, \(\one\) for the vector of
ones, and \(\mb0\) for the origin. We use \(|\cdot|\) for absolute
value, Euclidean norm, volume, or cardinality, and \(\cH^k\) for
\(k\)-dimensional Hausdorff measure. Sans serif capitals denote
discrete sets. We denote isometries by lowercase Greek letters. For
an isometry \(\gamma\) we write
\(\gamma\mb x=A_\gamma\mb x+\mb t_\gamma\), with \(A_\gamma\)
orthogonal. Products act from right to left. Angles in formulas
and numerical tables are in radians.

\section{From dominoes to Voronoi sites}\label{sec:domino}

The idea is to build a set of points, called \emph{sites}, by
sliding dominoes. Each site then gets a Voronoi cell consisting
of all points at least as close to that site as to any other.
We first describe the three-dimensional construction that suggested
the four-dimensional one.

In dimension \(d=3\) or \(4\), start with a cubical block of side
two, \([-\tfrac12,\tfrac32]^d\). The centers of its \(2^d\) unit
cubes are the points of \(\{0,1\}^d\). We label each cube by its
center, writing \(010\), for example, for the cube centered at
\((0,1,0)^T\). Two cubes whose labels differ only in position \(i\)
form a domino parallel to \(\mb e_i\).

\subsection{The three-dimensional model}
Remove the two opposite cubes \(000\) and \(111\). Tile the six
remaining cubes by the three dominoes
\[
 (010,110),\qquad (001,011),\qquad (100,101).
\]
Restore the deleted cubes and repeat the block with period two in
each direction. Each domino belongs to an infinite column of parallel
dominoes. Slide each column half a unit along its axis, carrying the
subdivision into unit cubes with it. The two restored cubes in each
block stay in place.

Modulo \(2\Z^3\) the new centers are
\[
 (0,0,0),\quad (1,1,1),\quad
 (\pm\tfrac12,1,0),\quad (0,\pm\tfrac12,1),\quad (1,0,\pm\tfrac12).
\]
These are the \(A15\) sites underlying the Weaire--Phelan construction
\cite{WP,BS}. The sites describe the starting geometry. Passing to
the equal-volume foam involves further adjustment of the interfaces.

\subsection{The four-dimensional construction}
In the four-cube no corner cubes need be set aside. Table~\ref{tab:dom}
tiles all sixteen unit cubes by eight dominoes of dimensions
\(1\times1\times1\times2\). In each row the second domino is obtained
by complementing all bits of the first. Thus each direction occurs
twice, and the sixteen strings occur exactly once.

\begin{table}[htbp]
\centering
\caption{The eight dominoes. In row \(i\), \(\mb a_i\) is the first
unit-cube center in the left pair.}
\label{tab:dom}
\begin{tabular}{@{}cccc@{}}
\toprule
Axis & First domino & Complementary domino & \(\mb a_i\)\\
\midrule
\(\mb e_1\)&\(0000\longleftrightarrow1000\)&\(1111\longleftrightarrow0111\)&\(\mb0\)\\
\(\mb e_2\)&\(0001\longleftrightarrow0101\)&\(1110\longleftrightarrow1010\)&\(\mb e_4\)\\
\(\mb e_3\)&\(0100\longleftrightarrow0110\)&\(1011\longleftrightarrow1001\)&\(\mb e_2\)\\
\(\mb e_4\)&\(0010\longleftrightarrow0011\)&\(1101\longleftrightarrow1100\)&\(\mb e_3\)\\
\bottomrule
\end{tabular}
\end{table}

Repeat the block by translations in \(2\Z^4\). Slide each column
half a unit along its axis. This lengthwise motion gives the tiling
its name, \emph{Jenga}, after the game.

Translation by \(\one\) exchanges the two parallel columns of each
type modulo \(2\Z^4\). Along the axis it shifts the pairing of the
unit cubes by one place.

Write \(\mb y=(y_1,y_2,y_3,y_4)^T\) for coordinates in this
construction. Inside the block of side two, the original unit-cube
centers are the vertices of a smaller box \(B=[0,1]^4\). Both have
center \(\tfrac12\one\). We call \(B\) the \emph{mirror box} because
reflections in its walls will reproduce the entire set of sites.

Let \(\Mset\) be the set of eight domino midpoints in
Table~\ref{tab:dom} before the slide, and let \(\Xset\) be the set
of all unit-cube centers after the slide. The sites in the mirror
box are precisely the original domino midpoints,
\begin{equation}\label{eq:midpoints}
 \Xset\cap B=\Mset
 =\bigcup_{i=1}^4\{\mb a_i+\tfrac12\mb e_i,\,
                       \one-\mb a_i-\tfrac12\mb e_i\}.
\end{equation}
Indeed, the slide puts one unit-cube center at the old midpoint
and the other a unit farther along the axis. Repetition gives all
integer translates of the midpoint along that column. Only the
point with axial coordinate \(1/2\) belongs to the box \(B\).
The transverse period is two, so the two complementary columns
give exactly the pair of sites in each row of \eqref{eq:midpoints}.
Reversing a slide gives the same sites.

The periods \(2\mb e_i\) and \(\one\) generate a lattice \(\Gamma\)
of translations. The whole set of sites is the union of eight
translates of this lattice,
\begin{equation}\label{eq:sites}
 \Gamma=2\Z^4+\Z\one,\qquad
 \Xset=\bigcup_{i=1}^4\ \bigcup_{\epsilon=\pm1}
   \bigl(\Gamma+\mb a_i+\tfrac{\epsilon}{2}\mb e_i\bigr).
\end{equation}
We call the Voronoi tiling of \(\Xset\) the \emph{Jenga seed}, since
we will later deform it. For each site \(\mb p\in\Xset\) let
\(C_{\mb p}\) denote its closed Voronoi cell.

\paragraph{Historical note.}
The first author found this Voronoi tiling on 17~February~2018 by
analogy with the Weaire--Phelan arrangement above. The analysis
remained unfinished and the construction unpublished. The second
author independently rediscovered it on 13~December~2026.

The eight dominoes in Table~\ref{tab:dom} give exactly Perezhogin's
perfect matching \(M^4_{11}\) of the vertices of the four-cube \(B\)
\cite[p.~54]{Perezhogin}. No square or three-dimensional face of
\(B\) has all its vertices paired within that face. Filmus
et al.~\cite[Theorem~60]{Filmus} prove that this property determines
the perfect matching up to symmetries of the cube.

Doubling all lengths after the slide gives a \(4\Z^4\)-periodic
tiling by cubes of side two with integer centers. It therefore
belongs to one of the \(744\) classes enumerated by Dutour
Sikiri\'c, Itoh and Poyarkov \cite[\S2]{DIP}. These works do not
address the perimeter of the Voronoi cells of the shifted centers.

\section{Symmetries and the exact perimeter}\label{sec:cell}

We first show that the Voronoi cells are congruent and have volume
one. We then find the facets of a single cell and compute its
perimeter. The same symmetries will later let us study a deformation
of the entire tiling by following just one facet.

\subsection{Reflections and symmetries of the mirror box}
Write \(\rho_i(a)\) for reflection in the coordinate hyperplane
\(y_i=a\), and abbreviate \(\rho_i(0)\) to \(\rho_i\). Let \(W\)
be the group generated by the reflections in the eight walls of
the mirror box \(B=[0,1]^4\). Its elements act independently on
each coordinate by \(y_i\mapsto\pm y_i+2k\), \(k\in\Z\).
The column description gives \(\Xset=W\Mset\). Thus the eight
midpoints in the box determine the whole set of sites.

To describe the symmetries of the marked box \((B,\Mset)\),
consider the cycle \(\tau\) of the last three
coordinates and the involution \(\sigma\) given by
\begin{equation}\label{eq:generators}
 \tau\mb y=(y_1,y_3,y_4,y_2)^T,\qquad
 \sigma\mb y=(y_3,1-y_2,y_1,y_4)^T .
\end{equation}
Table~\ref{tab:dom} verifies that both maps permute the sites.
To see that they generate all symmetries of the marked box, first
observe that the induced coordinate permutations generate \(S_4\)
and that \((\tau\sigma)^4\mb y=\one-\mb y\). A symmetry of the box
inducing the identity permutation can only complement individual
coordinates.
To preserve the pair of sites with \(y_i=1/2\), it must complement
all three other coordinates or leave all three alone. Applying this
for every \(i\) leaves precisely the identity and total complementation.
The symmetry group \(G_B=\langle\tau,\sigma\rangle\) of the marked
box therefore has order \(2\cdot24=48\). It acts transitively on
the eight sites, since it permutes the axes transitively and can
exchange the two sites on any given pair of parallel dominoes.

The box group \(G_B\) normalizes the reflection group \(W\), and
\(W\) acts simply transitively on the open unit boxes of the integer
grid. Together they generate a space group \(G=W\rtimes G_B\)
that acts transitively on the sites. It follows that all Voronoi
cells are congruent. We will see after Lemma~\ref{lem:cell} that
\(G\) is the full symmetry group of the tiling.

\paragraph{Why the cells have unit volume.}
The lattice \(\Gamma\) in \eqref{eq:sites} contains \(2\Z^4\)
with index two, so a fundamental region of \(\Gamma\) has volume
\(2^4/2=8\). There are eight sites modulo \(\Gamma\). Cutting the
cells along the boundary of the fundamental region and reassembling
the pieces by translations gives eight congruent cells of total
volume eight. Each has volume one.

\paragraph{Counting symmetries.}
The group \(G\) contains the translations in \(\Gamma\). Indeed
\(W\) contains translations by \(2\Z^4\), and composing inversion
with total complementation gives translation by \(\one\).
The signed coordinate permutations preserve \(\Gamma\), so these
translations form a normal subgroup.

There are eight unit boxes modulo \(\Gamma\), just as there are
eight sites. The stabilizer of a box modulo translations is
isomorphic to \(G_B\), since each symmetry preserving the box
modulo \(\Gamma\) has a unique translate preserving the box itself.
Orbit--stabilizer gives
\[
 |G/\Gamma|=8\cdot48=384.
\]
The linear parts of the reflections generate all sign changes, and
the permutations induced by \(\tau,\sigma\) generate \(S_4\). Hence the map
from \(G/\Gamma\) to the signed permutation group is onto.
That group also has order \(2^4\,4!=384\), so the map is an
isomorphism. In particular \(\Gamma\) is the full translation
subgroup of \(G\). Applying orbit--stabilizer to the eight sites
modulo \(\Gamma\) gives order \(384/8=48\) for a site stabilizer.

\subsection{The reference cell}
Choose the first domino midpoint \(\mb e_1/2\) in the mirror box
as the origin of a new coordinate frame. Reflecting the first
coordinate about \(1/4\) makes this change in a single step,
\begin{equation}\label{eq:framechange}
 \mb x=\rho_1(\tfrac14)\mb y
      =(\tfrac12-y_1,y_2,y_3,y_4)^T .
\end{equation}
In the new coordinates the mirror box \(B\) is
\([-\tfrac12,\tfrac12]\times[0,1]^3\). The reflection in
\eqref{eq:framechange} changes coordinates. It is not an element
of the space group \(G\). We retain the names of the geometric
symmetries, conjugating them by this reflection. In the notation
\(\rho_i(a)\) the coordinate value \(a\) always refers to the
frame in use. For example, the same mirror has equation \(y_1=0\)
in the construction frame and \(x_1=1/2\) in the cell frame.
The cycle and the involution in \eqref{eq:generators} become
\begin{equation}\label{eq:cellmaps}
 \tau\mb x=(x_1,x_3,x_4,x_2)^T,\qquad
 \sigma\mb x=(\tfrac12-x_3,1-x_2,\tfrac12-x_1,x_4)^T .
\end{equation}
The Voronoi cell \(C=C_{\mb0}\) at the origin is our
\emph{reference cell}. The involution \(\sigma\) exchanges the
origin with the \emph{reference neighbor}
\[
 \mb b=\sigma\mb0=(1/2,1,1/2,0)^T .
\]
The facet shared by \(C\) and \(C_{\mb b}\) will represent all
twenty-four oblique facets of \(C\).

Write \(G_D\) for the subgroup of \(G\) preserving a set \(D\)
and \(G_{\mb p}\) for the subgroup fixing a point \(\mb p\).
In particular, \(\Gz\) denotes the stabilizer of the reference
site, the origin in the cell frame.
The stabilizers of the mirror box and of the origin have the same
order but act on different objects.

\begin{center}
\small
\begin{tabular}{@{}llrl@{}}
\toprule
Group & Description & Order & Action used below\\
\midrule
\(G/\Gamma\) & Modulo translations &384& Average periodic fields\\
\(G_B\) & Box stabilizer &48& Permute eight fragments\\
\(\Gz\) & Site stabilizer &48& Permute two ends and \(24\) oblique facets\\
\bottomrule
\end{tabular}
\end{center}
The intersection \(G_B\cap\Gz\) has order six, since the box
group acts transitively on the eight sites in the box.

\begin{lemma}\label{lem:cell}
Let \(\varepsilon_{ijk}\) be the sign of the permutation
\((i,j,k)\) of \((2,3,4)\). The cell \(C\) is defined by
\begin{equation}\label{eq:cell}
 |x_1|\le\tfrac12,\qquad
 \varepsilon_{ijk}x_1+2|x_i|+|x_j|\le\tfrac32
 \quad\text{for all six permutations.}
\end{equation}
The facets shared with the cells at \(\pm\mb e_1\) are called
\emph{ends}. The other twenty-four facets are called \emph{oblique}.
Their neighboring sites form the orbit \(\Gz\mb b\) of the reference
neighbor. The site stabilizer \(\Gz\) consists of the maps
\begin{equation}\label{eq:parity}
 \mb x\longmapsto
 (\varepsilon_{ijk} x_1,\epsilon_2 x_i,\epsilon_3 x_j,\epsilon_4 x_k)^T,
 \qquad \epsilon_2,\epsilon_3,\epsilon_4\in\{-1,1\}.
\end{equation}
\end{lemma}

\begin{proof}
The reference cell \(C\) consists of the points at least as
close to the origin as to every other site \(\mb p\). Thus each
site gives the inequality \(2\mb x\cdot\mb p\le|\mb p|^2\). The sites \(\pm\mb e_1\) and
\[
 \tfrac12\varepsilon_{ijk}\mb e_1
      \ \pm\mb e_i\ \pm\tfrac12\mb e_j
\]
with independent signs occur by \eqref{eq:sites} and \eqref{eq:framechange}.
They give exactly \eqref{eq:cell}. Adding the two bounds in which
\(|x_i|\) is doubled gives \(|x_i|\le3/4\). Reflection in each
of the planes \(x_i=0\), \(i=2,3,4\), preserves the sites and the
proposed cell. We may therefore restrict attention to the mirror
box~\(B\).

Every site outside this box can be reflected strictly closer to
any interior point of the box. By \eqref{eq:midpoints} the box
contains the origin, the six sites just listed with positive
transverse signs, and \((0,1,1,1)^T\). The last comparison is
\(x_2+x_3+x_4\le3/2\), the average of the six oblique inequalities.
Continuity gives the result also on the walls.

At the midpoint \(\mb b/2\) the inequality for the reference
neighbor is the only equality. The maps in \eqref{eq:parity}
preserve the bounds
and permute the oblique equalities transitively. The axial midpoints
expose the two ends. These are the only parallel pair of facets.
A signed permutation fixing the site and cell must therefore preserve
the axial direction up to sign. The bounds force it to reverse the
first axis precisely when the permutation of the other axes is odd.
Since the site stabilizer has order \(48\), all maps in
\eqref{eq:parity} occur.
\end{proof}

To see that \(G\) is the full space group, let an arbitrary symmetry
of the tiling act on \(C\). By transitivity we may compose it with
an element of \(G\) so that it preserves \(C\). It fixes the origin,
which is the midpoint between the centroids of the two ends.
In each cell the unique parallel pair of facets determines an
unoriented axis. All four coordinate axes occur, so the symmetry
permutes them. It is therefore a signed permutation preserving
\(C\), and by Lemma~\ref{lem:cell} it belongs to \(\Gz\).
Since no oblique facet has a parallel mate, \(C\) lacks central
symmetry.

\subsection{One pentagon and two pyramid formulas}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to compute the perimeter of the reference cell \(C\).
By symmetry we need just two numbers, the three-dimensional volumes
\(\aend(C)\) of one end and \(\aobl(C)\) of one oblique facet.

Consider the end in \(x_1=1/2\). The three bounds in
\eqref{eq:cell} with \(\varepsilon_{ijk}=1\) imply the other three.
Expanding the absolute values gives twelve faces, congruent by
cyclic permutation and sign changes. The face shared with the
oblique facet toward the reference neighbor \(\mb b\) lies in
\(2x_2+x_3=1\), with \(x_2,x_3\ge0\). It is the pentagon given by
\[
 \tfrac14\le x_2\le\tfrac12,\qquad x_3=1-2x_2,\qquad
 |x_4|\le\min\{4x_2-1,(1-x_2)/2\}.
\]
The area element is \(\sqrt5\dd x_2\dd x_4\), so the pentagon has area
\[
 2\sqrt5\left(\int_{1/4}^{1/3}(4x_2-1)\dd x_2+
               \int_{1/3}^{1/2}\frac{1-x_2}{2}\dd x_2\right)
   =\frac{\sqrt5}{8}.
\]
Its plane in the end is at distance \(1/\sqrt5\) from the end center.
Coning the twelve pentagons to that center gives
\(\aend(C)=12(\sqrt5/8)/(3\sqrt5)=1/2\).

Now cone the facets of \(C\) to the origin. Each lies halfway to
the corresponding neighboring site, so the heights are \(1/2\) at
the ends and \(|\mb b|/2=\sqrt6/4\) at the oblique facets. Counting
facets and using \(|C|=1\) in the pyramid formula gives
\begin{equation}\label{eq:pyramid}
 P(C)=2\aend(C)+24\aobl(C),\qquad
 4=\aend(C)+12|\mb b|\aobl(C).
\end{equation}
It follows that \(\aobl(C)=7\sqrt6/72\) and \(P(C)=1+7\sqrt6/3\).

For comparison, the lattice \(D_4\) consists of the integer vectors
in \(\R^4\) with even coordinate sum. Its Voronoi cell at the origin
is the regular \(24\)-cell
\(\{|x_i|+|x_j|\le1,\ i<j\}\) \cite[\S5.2]{CN}.
Its volume is the lattice covolume \(2\) and its
inradius is \(1/\sqrt2\). Scaling to unit volume gives inradius
\(2^{-3/4}\). The pyramid formula gives \(P_{24}=4\cdot2^{3/4}\).
Finally \(\sqrt6<49/20\) and \((403/60)^4<2^{11}\), proving
\eqref{eq:main}.
\end{proof}

\section{Geometry of the eight sites}\label{sec:incidence}

\subsection{The dominoes and the Hopf fibration}\label{sec:hopf}
Quaternions explain the domino directions in Table~\ref{tab:dom}.
The variational argument in Section~\ref{sec:exist} is independent of this description.

Return to the box coordinates \(\mb y\) of Section~\ref{sec:domino}.
For this calculation take the box center \(\tfrac12\one\) as origin
and identify \(\mb y-\tfrac12\one\) with a quaternion in the basis
\(1,i,j,k\). The sixteen unit-cube centers before the slide are now
\(\tfrac12(\pm1,\pm1,\pm1,\pm1)^T\). Write
\[
 Q_8=\{\pm1,\pm i,\pm j,\pm k\},\qquad q=(i+j+k)/\sqrt3,\qquad q^2=-1 .
\]
For each element \(d\) of the quaternion group \(Q_8\), a domino
midpoint and the pair of unit-cube centers on either side of it
are given by
\[
 u_d=\tfrac{\sqrt3}{2}dq,\qquad
 \{u_d-\tfrac12 d,\ u_d+\tfrac12 d\}.
\]
Indeed \(d=-1,i,j,k\) gives the four left pairs of
Table~\ref{tab:dom}, and changing the sign gives their complements.
Right multiplication by \(q\) is a rotation of \(\R^4\). Thus the
midpoints form a regular \(16\)-cell, a rotated copy of \(Q_8\)
scaled by \(\sqrt3/2\).

For a unit quaternion \(p\), let \(V(p)=-pq\). Left translation
carries the unit tangent vector \(-q\) at \(1\) to \(V(p)\), so
the field is left-invariant and nowhere zero. At each normalized
midpoint \(V(dq)=d\), the direction of its domino. The integral
curves \(p\exp(-tq)\) are the great-circle fibers of the Hopf map
\(p\mapsto pqp^{-1}\) to the sphere of unit imaginary quaternions
\cite{Lyons}. The eight points \(dq\) lie in antipodal pairs on
four fibers. Their images \(dqd^{-1}\) are
\[
 \tfrac1{\sqrt3}\{(1,1,1)^T,(1,-1,-1)^T,
                  (-1,1,-1)^T,(-1,-1,1)^T\},
\]
the vertices of a regular tetrahedron.

Let \(w=\exp(\pi q/3)=(1+i+j+k)/2\). Since
\(w^2=(-1+i+j+k)/2\) and \(w^3=-1\), the two points of each
pair are \(dw^2,dw\). With the axial points \(Q_8\) they give
the Hurwitz units, forming the binary tetrahedral group
\cite[\S11.2]{Voight}
\[
 2T=Q_8\ \sqcup\ Q_8 w\ \sqcup\ Q_8 w^2 .
\]
These are the vertices of the regular \(24\)-cell in the proof of
Theorem~\ref{thm:main}. On each fiber the six points \(dw^r\),
\(0\le r<6\), form a regular hexagon. Deleting \(d,-d\) leaves
the opposite edges in Figure~\ref{fig:hopf}. There is an irony in
this construction. The regular \(24\)-cell itself supplies the domino
matching that leads, after the columns slide, to a honeycomb of
smaller perimeter.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.44\linewidth}
\centering
\begin{tikzpicture}[scale=1.80,font=\small,line cap=round]
 \draw[ink!45] (0,0) circle (1);
 \draw[ink!70,thin] (0:1) -- (60:1) -- (120:1) -- (180:1)
                  -- (240:1) -- (300:1) -- cycle;
 \draw[ink!55,dashed] (0:1) -- (180:1);
 \draw[teal,very thick] (120:1) -- (60:1) (240:1) -- (300:1);
 \foreach \a in {60,120,240,300} \fill[teal] (\a:1) circle (1.3pt);
 \foreach \a in {0,180} \fill[ink] (\a:1) circle (1.3pt);
 \node[right] at (0:1) {\(d\)};
 \node[left] at (180:1) {\(-d\)};
 \node[above right] at (60:1) {\(dw\)};
 \node[above left] at (120:1) {\(dw^2\)};
 \node[below left] at (240:1) {\(-dw\)};
 \node[below right] at (300:1) {\(-dw^2\)};
 \fill[ocher] (0,0.8660254) circle (1.4pt) (0,-0.8660254) circle (1.4pt);
 \node[below] at (0,0.8660254) {\(u_d\)};
 \node[above] at (0,-0.8660254) {\(-u_d\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\caption{One Hopf fiber in the plane spanned by \(d\) and \(dq\).
The two highlighted chords join the unit-cube centers of the two
parallel dominoes. Each chord has length one. Its midpoint lies
at distance \(\sqrt3/2\) from the box center.}
\label{fig:hopf}
\end{minipage}
\end{figure}

\subsection{The box center as a Voronoi vertex}
The eight domino midpoints are precisely the sites in the mirror
box \(B\) after the slide. Each is at distance \(\sqrt3/2\)
from the box center.
Any site outside the box can be brought strictly closer to the
center by successive wall reflections until it is inside. Thus
exactly eight Voronoi cells meet at the box center. The convex hull
of their sites, the \emph{Delaunay polytope} of this vertex, is the
regular \(16\)-cell just described.

In the coordinates of the reference cell \(C\), the box center is
\((0,1/2,1/2,1/2)^T\) by \eqref{eq:framechange}. Only six of the
other seven cells share a facet of \(C\) there. The seventh has
site \((0,1,1,1)^T\), whose redundant inequality appeared in the
proof of Lemma~\ref{lem:cell}. The same local pattern, the cone over
the two-skeleton of a four-cube, also occurs in the regular
\(24\)-cell honeycomb \cite{BrakkeCone,CN}.

\subsection{The two kinds of facets}
Figure~\ref{fig:facets} shows the facets of the reference cell
as three-dimensional polyhedra. An end is a pyritohedron with
twelve pentagonal faces. Each oblique facet has nine faces, two
pentagons sharing an edge, six kites, and one rhombus. Each face
marks a junction of three cells. We retain the names of the faces
for these junctions even when they bend. Appendix~\ref{app:faces}
gives the full list of incidences.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line join=round,line width=.58pt,draw=ink!75!black]
\useasboundingbox (-2.2,-2.36) rectangle (2.2,1.9);
\draw[fill=ink!21] (1.434,-1.148) -- (1.521,-0.760) -- (1.565,0.512) -- (1.521,1.156) -- (1.434,0.289) -- cycle;
\draw[fill=ink!54] (-0.130,-0.941) -- (0.391,-1.728) -- (1.434,-1.148) -- (1.434,0.289) -- (0.391,0.188) -- cycle;
\draw[fill=ink!39] (-0.424,-1.800) -- (0.391,-1.728) -- (-0.130,-0.941) -- (-1.565,-0.512) -- (-1.521,-1.156) -- cycle;
\draw[fill=ink!50] (0.391,0.188) -- (1.434,0.289) -- (1.521,1.156) -- (0.424,1.800) -- (-0.424,1.074) -- cycle;
\draw[fill=ink!30] (-1.434,1.148) -- (-1.521,0.760) -- (-0.424,1.074) -- (0.424,1.800) -- (-0.391,1.728) -- cycle;
\draw[fill=ink!62] (-1.565,-0.512) -- (-0.130,-0.941) -- (0.391,0.188) -- (-0.424,1.074) -- (-1.521,0.760) -- cycle;
\node[font=\small] at (0,-2.12) {End facet};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[line join=round,line width=.58pt,draw=ink!75!black]
\useasboundingbox (-2.2,-2.36) rectangle (2.2,1.9);
\draw[fill=ink!64] (-0.662,-1.236) -- (0.476,-1.078) -- (0.476,0.435) -- (-0.662,0.780) -- (-1.230,-0.181) -- cycle;
\draw[fill=ink!39] (0.476,-1.078) -- (1.012,-1.017) -- (1.281,0.147) -- (1.012,0.999) -- (0.476,0.435) -- cycle;
\draw[fill=teal!46] (-0.662,0.780) -- (0.476,0.435) -- (1.012,0.999) -- (-0.426,1.800) -- cycle;
\draw[fill=teal!26] (-1.263,0.178) -- (-1.230,-0.181) -- (-0.662,0.780) -- (-0.426,1.800) -- cycle;
\draw[fill=teal!18] (-0.662,-1.236) -- (-0.426,-1.225) -- (1.012,-1.017) -- (0.476,-1.078) -- cycle;
\node[font=\small] at (0,-2.12) {Oblique facet};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[line join=round,line width=.58pt,draw=ink!75!black]
\useasboundingbox (-2.2,-2.36) rectangle (2.2,1.9);
\draw[fill=teal!40] (-0.505,-1.800) -- (1.003,-0.993) -- (1.221,-0.225) -- (0.289,-0.507) -- cycle;
\draw[fill=teal!22] (1.003,0.949) -- (0.565,1.112) -- (-0.586,1.276) -- (-0.505,1.113) -- cycle;
\draw[fill=teal!58] (0.289,-0.507) -- (1.221,-0.225) -- (1.003,0.949) -- (-0.505,1.113) -- cycle;
\draw[fill=teal!22] (-1.162,0.265) -- (-1.300,-0.180) -- (-0.505,1.113) -- (-0.586,1.276) -- cycle;
\draw[fill=ocher!58] (-0.505,-1.800) -- (0.289,-0.507) -- (-0.505,1.113) -- (-1.300,-0.180) -- cycle;
\node[font=\small] at (0,-2.12) {Rhombic side};
\end{tikzpicture}
\caption{Orthographic views in the three-dimensional affine spans of
the facets. The two right views show the same facet. Pentagons are
blue, kites green and the rhombus ocher. Scales differ between views.}
\label{fig:facets}
\end{figure}

\section{Equivariant variations and existence}\label{sec:exist}

We now allow the facets of the Jenga seed to bend and its junctions
to move. To keep neighboring cells fitted together, we deform all
of space by a single map. We seek the least possible perimeter of
one cell under deformations preserving the symmetries of the seed.

\subsection{Chambers, volumes, and the area of a period}
Let \(\Phi\) be a bi-Lipschitz homeomorphism of \(\R^4\). We require
it to be \emph{equivariant} under the space group \(G\) of the seed,
meaning that \(\Phi\gamma=\gamma\Phi\) for every \(\gamma\in G\).
We call the image of a seed cell a \emph{chamber} and the image of a
facet a \emph{film}. Write \(E_{\mb p}=\Phi(C_{\mb p})\) for the
chamber labeled by the original site \(\mb p\) and \(E=\Phi(C)\)
for the reference chamber. A film belongs to two chambers, and a
\emph{triple sheet} is the two-dimensional junction of three films.
The map preserves these incidences without prescribing any angles.

Two symmetries send the origin to the same site exactly when they
belong to the same left coset of the site stabilizer \(\Gz\).
Consequently the chambers of the image partition \(\cE\) are
\(E_{\gamma\mb0}=\gamma E\), indexed by the cosets
\(\gamma\Gz\in G/\Gz\). All chambers are congruent.

To see why their volumes remain one, choose a set \(\mathsf P\)
of eight sites, one from each translation class modulo the lattice
\(\Gamma\). Since the chambers tile space, their indicator functions
satisfy
\[
 \sum_{\mb p\in\mathsf P}\sum_{\mb t\in\Gamma}
  \chi_{E_{\mb p}+\mb t}=1
  \quad\text{almost everywhere.}
\]
Integrate this identity over a fundamental region of \(\Gamma\).
For each site \(\mb p\), translating the pieces of its chamber back
together gives \(|E_{\mb p}|\). Hence \(8|E|=8\), even though the
deformation \(\Phi\) need not preserve volume pointwise.

\paragraph{Perimeter.}
For a deformed chamber we can still use the area of the whole
boundary. To allow limits in which parts of a boundary disappear,
we use the variational definition
\[
 P(E)=\sup_{\mb v}\int_E\diver\mb v\dd\mb x ,
\]
where \(\mb v\) ranges over smooth compactly supported vector fields
with \(|\mb v|\le1\). This definition applies to every measurable
set and ignores changes on sets of volume zero. For a bi-Lipschitz
image of the seed cell, the boundary has finite \(\cH^3\)-measure
and both sides have positive lower density at every boundary
point. Hence \(P(E)=\cH^3(\partial E)\) in this class
\cite[Chs.~15--16]{Maggi}.

\paragraph{Area per period.}
To count each interface once, define the area of a periodic
partition \(\cE\) with these labels by
\begin{equation}\label{eq:period}
 \cI(\cE)=\frac12\sum_{\mb p\in\mathsf P}P(E_{\mb p}).
\end{equation}
We use the full Euclidean perimeter of each representative chamber,
including any interface with a translate of itself. For equivariant
deformations the eight perimeters agree, so \(\cI(\cE)=4P(E)\).
We take all film tensions equal to one and assign no energy to
the junctions.

\subsection{First variation and symmetry}
A smooth \(\Gamma\)-periodic vector field \(\mb v\) moves the
chambers by its flow. Write \(\delta\cI_{\cE}(\mb v)\) for the
derivative of the area of a period at time zero. For sets of finite
perimeter this derivative exists and is linear in \(\mb v\)
\cite[Ch.~17]{Maggi}. A smooth film \(F\) with unit normal \(\nv\)
and piecewise smooth boundary contributes once to the derivative.
Integration by parts separates the interior and boundary terms,
\begin{equation}\label{eq:first}
 \int_F\diver_F\mb v\dA
   =\int_F 3H_F(\mb v\cdot\nv)\dA
       +\int_{\partial F}\mb v\cdot\etav\dd\cH^2 .
\end{equation}
Here \(H_F=\tfrac13\diver_F\nv\) is the mean curvature, positive
on a sphere with its outward orientation.
The unit conormal \(\etav\) lies in the tangent space of \(F\)
and points out of the film perpendicular to its boundary.

We call the partition \emph{stationary} if this derivative vanishes
for every smooth \(\Gamma\)-periodic field. Such a field can break
the symmetry of the partition. To see why equivariant variations
alone suffice to test stationarity, we average the field before
passing from the area of a period to the perimeter of one chamber.

\begin{lemma}[Averaging]\label{lem:average}
Let \(\cE\) be a \(G\)-invariant labeled partition of locally
finite perimeter. For a smooth \(\Gamma\)-periodic field \(\mb v\),
average its images under the \(384\) symmetries modulo translations,
\[
 \overline{\mb v}=\frac1{384}\sum_{\gamma\in G/\Gamma}\gamma_*\mb v,
 \qquad
 (\gamma_*\mb v)(\mb x)=A_\gamma\mb v(\gamma^{-1}\mb x).
\]
Then the flow of \(\overline{\mb v}\) commutes with \(G\) and
\(\delta\cI_{\cE}(\overline{\mb v})=\delta\cI_{\cE}(\mb v)\).
\end{lemma}

\begin{proof}
Periodicity makes the summands independent of the chosen lifts.
The average is invariant, hence so is its flow under conjugation.
Each isometry in \(G\) permutes the eight chambers modulo
translations and preserves perimeter, so conjugating the flow
leaves the total area of a period unchanged. Differentiation and
linearity give the identity. Along the averaged flow the chambers
remain congruent, so we may now use \(\cI=4P(E)\).
\end{proof}

\begin{proposition}[Strict equivariant descent]\label{prop:descent}
There is a smooth equivariant flow that strictly decreases the perimeter of the
Jenga seed for all sufficiently small positive times.
\end{proposition}

\begin{proof}
Return to the pentagon in the proof of Theorem~\ref{thm:main}.
The three cells meeting there have sites at the origin, the end
neighbor \(\mb e_1\), and the reference neighbor \(\mb b\).
The triangle of these sites has side lengths
\(1,\sqrt{3/2},\sqrt{3/2}\). Its angles are supplementary to the
three Voronoi sectors in a normal plane. The sector angles are
\(\alpha,\alpha,\beta\), where
\begin{equation}\label{eq:bad}
 \alpha=\pi-\arccos(1/\sqrt6),\qquad
 \beta=\pi-\arccos(2/3).
\end{equation}
Since \(\alpha<2\pi/3<\beta\), the three unit conormals cannot
sum to zero.
On a small ball about an interior point of this pentagon take the
negative of their sum times a nonnegative smooth cutoff positive at
the point. The ball misses every other junction. The films are flat,
so \eqref{eq:first} gives strictly negative variation. Periodize and
apply Lemma~\ref{lem:average}. The averaged flow preserves the
volumes by the tiling identity and decreases the reference perimeter.
\end{proof}

\subsection{Two compactness arguments}
Let \(\cA\) be the class of reference chambers \(E=\Phi(C)\) under
equivariant bi-Lipschitz deformations. We can control a minimizing
sequence in two ways. First, we can bound the distortion. For
\(L>1\) let \(\cA_L\) consist of chambers admitting a deformation
with
\begin{equation}\label{eq:L}
 L^{-1}|\mb x-\mb z|\le|\Phi(\mb x)-\Phi(\mb z)|
             \le L|\mb x-\mb z| \qquad(\mb x,\mb z\in\R^4).
\end{equation}
Write \(m(L)=\inf_{E\in\cA_L}P(E)\). Since the classes are nested
and exhaust \(\cA\), the infimum over all deformations is
\[
 m_\infty=\inf_{E\in\cA}P(E)=\lim_{L\to\infty}m(L).
\]

Alternatively, we can take limits of chambers without requiring
convergence of the maps. Identify sets that agree up to a set
of volume zero. Write \(\overline{\cA}^{\,L^1}\) for the closure
in the distance \(|E\mathbin{\triangle}E'|\), the volume of the
symmetric difference, and put
\[
 m_{\mathrm{cl}}=\inf_{E\in\overline{\cA}^{\,L^1}}P(E).
\]
We measure the perimeter of the limiting chamber itself.
Membership in the closure requires convergence in volume alone.
The perimeter of the limit may be strictly smaller than the
lower limit of the perimeters. By inclusion,
\(m_{\mathrm{cl}}\leq m_\infty\). Equality is an open question.

\begin{samepage}
\begin{theorem}\label{thm:ambient}
\begin{enumerate}
\item For every \(L>1\) a chamber \(E_L\in\cA_L\) attains
\(m(L)<P(C)\), preserving all labeled incidences.
Its partition is stationary if
\[
 \liminf_{s\downarrow0}\frac{m(L)-m(Le^s)}{s}=0 .
\]
In particular, it suffices that \(m(L)=m(L')\) for some \(L'>L\).
\item If a minimizing sequence for \(\cA\) admits a common bound
\eqref{eq:L}, then \(\cA\) contains a minimizer whose partition is
stationary.
\item The minimum \(m_{\mathrm{cl}}\) over the closure is attained.
The copies of any minimizer under \(G\), labeled by the original
sites, give a stationary periodic partition into unit volumes
up to null sets.
\end{enumerate}
\end{theorem}
\end{samepage}

The distortion bound in (1) may restrict the variations.
In (2) the common bound on a minimizing sequence is an additional
hypothesis. In (3) the chambers may be disconnected.

Even without a common distortion bound, first variations tend
to zero along every minimizing sequence in \(\cA\). We prove
this together with the theorem. For the partition \(\cE\)
generated by any chamber \(E\in\cA\) we have
\begin{equation}\label{eq:almost}
 |\delta\cI_{\cE}(\mb v)|
 \le 8\sqrt{3P(E)\bigl(P(E)-m_\infty\bigr)}\,\|D\mb v\|_\infty ,
\end{equation}
where the derivative is measured in the operator norm.

\begin{proof}
\emph{Compactness of the maps.}
Every integer coordinate hyperplane in the construction frame is
a mirror. Commutation preserves each mirror and therefore each
strip between successive mirrors. In the cell frame the reference
chamber is confined to \([-\tfrac12,\tfrac12]\times[-1,1]^3\).
The other chambers lie in its group images. Both the maps and
their inverses are locally uniformly bounded.

For (1), choose maps realizing a minimizing sequence. Arzel\`a--Ascoli
and a diagonal argument give locally uniform convergence of a
subsequence of the maps and their inverses. The limits are mutual
inverses, commute with \(G\) and satisfy \eqref{eq:L}. The limiting
map sends \(\partial C\) to a set of zero four-volume. Off that set
the cell indicators converge pointwise by convergence of the inverses.
Bounded support gives \(L^1\) convergence, and lower semicontinuity of
perimeter \cite[Ch.~12]{Maggi} gives the minimum. The limiting
homeomorphism preserves every incidence. The flow of
Proposition~\ref{prop:descent} satisfies any prescribed bound \(L>1\)
for sufficiently short times, which gives the strict inequality.
Under the hypothesis of (2), the same argument gives a minimizer
in \(\cA\).

\emph{First variation in (1) and (2).}
We may assume \(\|D\mb v\|_\infty=1\), since constant fields give
zero variation. Let \(\mb w\) be the average in Lemma~\ref{lem:average}.
For \(0<t<1\) both maps \(\mathrm{id}\pm t\mb w\) are equivariant
bi-Lipschitz homeomorphisms by the contraction principle. Both
Lipschitz constants, for the map and its inverse, are at most
\((1-t)^{-1}\).

On a tangent three-plane \(T\) write \(a=\diver_T\mb w\).
The mean of the three squared singular values of the restricted
differential is at most \(1+t^2\pm2ta/3\). Their geometric mean
gives the first bound on the area Jacobian below. For the second
use the chord of the convex function of \(a\) on \([-3,3]\).
\[
 J_T(\mathrm{id}\pm t\mb w)
 \le (1+t^2\pm 2ta/3)^{3/2}
 \le 1+3t^2\pm(t+t^3/3)a .
\]
Put \(p=P(E)\) and let \(m\) be a lower bound for the perimeters
of both images of \(E\). Integrating over a period, using
\(\cI(\cE)=4p\) and choosing the better sign gives
\[
 (t+t^3/3)|\delta\cI_{\cE}(\mb v)|
 \le 4(p-m)+12pt^2 .
\]

For (1), take \(E=E_L\) and \(t=1-e^{-s}\). Both images belong
to \(\cA_{Le^s}\), so we may take \(m=m(Le^s)\). Divide by \(s\)
and take the lower limit as \(s\downarrow0\). Since \(t/s\to1\),
the condition in (1) gives stationarity.

For any \(E\in\cA\) take \(m=m_\infty\) and
\(t=\sqrt{(p-m_\infty)/(3p)}\) if \(p>m_\infty\).
If \(p=m_\infty\), let \(t\downarrow0\). This proves
\eqref{eq:almost} and the stationarity assertion in (2).

\emph{Compactness of the chambers.}
For (3) the fixed support box applies throughout the closure.
The seed gives a finite upper bound, so compactness for sets of finite
perimeter in a larger open box and lower semicontinuity
\cite[Ch.~12]{Maggi} give a minimum. The stabilizer identities
and volumes pass to the limit. Only finitely many translated support
boxes meet a given compact set, hence the tiling identity passes to
the limit in \(L^1_{\rm loc}\). Smooth equivariant flows preserve the
closure, since their Jacobians are bounded on a period and their
actions are continuous in the symmetric-difference metric. Apply
Lemma~\ref{lem:average} once more.
\end{proof}

For a related problem with one fundamental domain see
Cesaroni and Novaga \cite{CNcells}.

\subsection{Which neighbors remain in contact?}\label{sec:contacts}

One restriction on the labels survives passage to the limit.
In the interior of a mirror box only the eight sites in its
closure can occur. For the seed, reflection in a separating wall
brings any outside site strictly closer to the point in question.
Every equivariant deformation preserves the box, and the restriction
passes to the limit by convergence of the labeled chambers.
The box group permutes the eight fragments transitively, so each
has volume \(1/8\).

In a limit in volume, changing the representative of a chamber on
a null set can change its topological boundary. We therefore count
the interface between labels \(\mb p,\mb q\) on their common
reduced boundary
\(\partial^*E_{\mb p}\cap\partial^*E_{\mb q}\).
The reduced boundary carries the perimeter measure and has a
measure-theoretic unit normal. Almost every interface point belongs
to the reduced boundaries of exactly two chambers
\cite[Chs.~15--16]{Maggi}. We say that the labels are in
\emph{contact} if this interface has positive \(\cH^3\)-measure.
Sites differing by a period still count as distinct labels.
Persistence of a contact means only that its area stays positive.
It leaves open the number of pieces of the interface and the
way they meet other interfaces.

\begin{theorem}[Persistence of the original neighbors]\label{thm:persist}
For every chamber of finite perimeter in \(\overline{\cA}^{\,L^1}\),
each of its \(24\) original oblique neighbors shares an interface
of area at least \(1/16\).

For every minimizer over the closure, both end neighbors
also remain in contact. In fact, let \(F\) be either end interface
and \(\mb z\) the center of the corresponding end of the seed.
In the ball \(B_r(\mb z)\) of radius \(r\) about this center we have
\[
 \liminf_{r\downarrow0}
 \frac{\cH^3(F\cap B_r(\mb z))}{(4\pi/3)r^3}>\frac1{100}.
\]
\end{theorem}

The proof in Appendix~\ref{app:persist} uses the symmetry of
the eight fragments in a box for the oblique contacts. For an
end it compares the density of interfaces at a grid vertex with
the density at the box center. New contacts may also form.

\section{Plateau conditions and the shape of the films}\label{sec:laws}

\subsection{From stationarity to the angle laws}
For a \(G\)-invariant partition, Lemma~\ref{lem:average} turns
stationarity under equivariant flows into stationarity under all
periodic flows. The result below therefore applies to the stationary
partitions of Theorem~\ref{thm:ambient} wherever they are regular.

\begin{theorem}[Plateau conditions]\label{thm:plateau}
Let a periodic partition of \(\R^4\) be stationary for interface
area with equal film tensions and no junction energy. Suppose the
films and junctions under consideration are smooth, with limiting
tangent planes along their boundaries. Then the three Plateau
conditions hold.
\begin{enumerate}
\item \emph{Films.} Each facet is a minimal hypersurface.
Its mean curvature vanishes throughout its smooth interior.
\item \emph{Triple sheets.} Along a two-dimensional junction of
three films, the films meet at 120 degrees. In a normal plane
the three sector angles are each \(2\pi/3\).
\item \emph{Four-cell lines.} Along a curve where four chambers
meet, take a three-dimensional section normal to the curve.
Suppose the four triple sheets give four tangent rays, joined
pairwise by six planar film sectors bounding four nondegenerate
convex cones. Then the rays meet pairwise at the tetrahedral angle
\(\arccos(-1/3)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Periodizing a test field supported in a small ball gives the local
first variation formula \eqref{eq:first}. In the interior of a
film \(F\), the normal component of the field is arbitrary. Thus
\(H_F=0\).

Along a triple sheet the three boundary terms in \eqref{eq:first}
have the same displacement. Its coefficient must vanish, so the
outward unit conormals satisfy
\begin{equation}\label{eq:120}
 \etav_1+\etav_2+\etav_3=\mb0 .
\end{equation}
Squaring \(\etav_1+\etav_2=-\etav_3\) gives
\(\etav_1\cdot\etav_2=-1/2\), and likewise for the other pairs.
The conormals therefore make angles of \(2\pi/3\) in the normal
plane. The two outward film normals of a single chamber make the
supplementary angle and have scalar product \(1/2\).

At a four-cell line, intersect the transverse tangent sectors with
the unit sphere in the normal three-space. The four triple sheets
give four points on the sphere, and the six films give the
great-circle arcs joining them. Each of the four spherical triangles
has all three angles equal to \(2\pi/3\) by the triple-sheet law.
The spherical cosine rule for angles gives the length \(s\) of
each side,
\[
 \cos s=
 \frac{\cos(2\pi/3)+\cos^2(2\pi/3)}{\sin^2(2\pi/3)}
 =\frac{-1/2+1/4}{3/4}=-\frac13 .
\]
This is the angle between the corresponding triple sheets.
\end{proof}

The tetrahedral angle is a consequence of the triple-sheet law
and the transverse geometry, with no additional line tension.
For regularity in three dimensions see Taylor \cite{Taylor}.
Appendix~\ref{app:vertices} deals separately with isolated vertices.

\begin{remark}[Pressures]
In the prescribed-volume problem with common tension \(\lambda\),
the pressure multipliers satisfy \(p_i-p_j=3\lambda H_{ij}\)
with the normal pointing from chamber \(i\) to chamber \(j\).
The volume gained by one is lost by the other. On a connected
adjacency graph the pressures are unique up to an additive constant.
Normalize their sum over the eight labels of a period to zero.
Every symmetry preserves the normalized assignment, so transitivity
forces equal pressures. Equal volumes alone would not suffice.
\end{remark}

\subsection{Two planar ends and twenty-four curved films}\label{sec:bend}
We now specialize to a stationary equivariant deformation of the
Jenga seed. Here we take \(E_{\mb p}\) to be the closed chamber
labeled by the original site \(\mb p\). For adjacent pairs and incident triples
denote the common film and triple sheet, respectively, by
\[
 F(\mb p,\mb q)=E_{\mb p}\cap E_{\mb q},\qquad
 Y(\mb p,\mb q,\mb r)=E_{\mb p}\cap E_{\mb q}\cap E_{\mb r}.
\]

The two ends of the reference chamber \(E\) stay in the planes
\(x_1=\pm1/2\), since the deformation commutes with the reflections
\(\rho_1(\pm1/2)\) in these planes. Their outlines may change.

All oblique films of \(E\) are congruent. We study the one facing
the reference neighbor \(\mb b=(1/2,1,1/2,0)^T\). Write
\(F=F(\mb0,\mb b)\) for this film and \(\nv\) for its unit normal
pointing out of \(E\). The original facet lies in the perpendicular
bisector \(x_1+2x_2+x_3=3/2\) of the segment from \(\mb0\) to
\(\mb b\), with unit normal \(\mb n=\mb b/|\mb b|\).

Two symmetries preserve \(F\). The involution \(\sigma\) of
\eqref{eq:cellmaps} exchanges the sites \(\mb0,\mb b\), and the
reflection \(\rho_4\) in \(x_4=0\) fixes both. We also need the
signed transposition \(\kappa\mb x=(-x_1,x_3,x_2,x_4)^T\)
in the site stabilizer \eqref{eq:parity}.

\begin{proposition}\label{prop:rotation}
Suppose the deformation is equivariant and stationary. Assume
the regularity and tangent cone hypotheses of
Theorem~\ref{thm:plateau}. Each oblique film contains a straight
segment at whose endpoints the limiting outward normals of the
film make the angle
\[
 \arccos\frac{1+\sqrt2}{\sqrt6}
 =\arctan(3-2\sqrt2)=0.169918\ldots .
\]
At some interior point of this segment a principal curvature has
absolute value at least \(\sqrt2\arctan(3-2\sqrt2)>0.2403\).
In particular, none of the twenty-four oblique films is planar.
\end{proposition}

\begin{proof}
The common fixed line of \(\rho_4,\sigma\) contains
\[
 \boldsymbol\ell(s)=(s,\tfrac12,\tfrac12-s,0)^T,\qquad
 0\le s\le\tfrac12 .
\]
By \eqref{eq:cell} the open segment lies in the seed film interior.
The endpoint \(\mb x_-=\boldsymbol\ell(0)\) lies on the rhombic
triple sheet and is the unique point on this line fixed by \(\kappa\).
The endpoint \(\mb x_+=\boldsymbol\ell(1/2)\) lies on a four-cell line
and is the unique point on the fixed line also fixed by \(\rho_1(1/2)\).
Equivariance fixes both endpoints and preserves the segment as a set.

Let \(\nv_-\) and \(\nv_+\) be the limits of \(\nv\) at the two
endpoints. Along the segment \(\rho_4\) preserves the two chambers and
\(\sigma\) exchanges them. Thus \(A_{\rho_4}\nv=\nv\) and
\(A_\sigma\nv=-\nv\), so
\[
 \nv=(\nu_1,\nu_2,\nu_1,0)^T,\qquad 2\nu_1^2+\nu_2^2=1 .
\]
At each endpoint we use the same consequence of
Theorem~\ref{thm:plateau}. The outward normals of the two films
of a chamber along a triple sheet have scalar product \(1/2\).

At \(\mb x_-\) the other normal of \(E\) is
\(A_\kappa\nv_-=(-\nu_1,\nu_1,\nu_2,0)^T\). The scalar product
condition gives \(-\nu_1^2+2\nu_1\nu_2=1/2\). Combining this
with the unit length equation gives \((\nu_2-2\nu_1)^2=0\).

At \(\mb x_+\) approach along the triple sheet on the end
\(x_1=1/2\). Its end normal is \(\mb e_1\), so
\(\nu_1=1/2\) and \(\nu_2^2=1/2\).

To determine the signs, consider two further segments in \(C\),
\[
 (0,t,t,0)^T,\qquad (\tfrac12,t,0,0)^T,\qquad
 0\leq t\leq\tfrac12 .
\]
They end at \(\mb x_-\) and \(\mb x_+\), respectively. The
first line is the common fixed set of \(\kappa\) and \(\rho_4\).
The second is the intersection of the three mirrors
\(x_1=1/2,\ x_3=x_4=0\). On either line the initial point
is singled out by the additional mirror \(x_2=0\).
Equivariance therefore preserves each segment, so both lie in
the closed chamber \(E\).

The tangent cone of \(E\) at \(\mb x_-\) is convex by the
triple-sheet law, and at \(\mb x_+\) it is convex by hypothesis.
The limiting film normals support these cones. The directions
back along the two segments give
\(\nv_-\cdot(\mb e_2+\mb e_3)\geq0\) and
\(\nv_+\cdot\mb e_2\geq0\). Thus
\begin{equation}\label{eq:ends}
 \nv_-=\mb n=(1,2,1,0)^T/\sqrt6,\qquad
 \nv_+=(1/2,1/\sqrt2,1/2,0)^T .
\end{equation}
Their scalar product is \((1+\sqrt2)/\sqrt6\). Along the
original segment the unit normal traces a path on the unit sphere
of length at least the angle between these values. Its speed
with respect to arc length on the segment is bounded by the largest
absolute principal curvature, the operator norm of the shape
operator. Since the segment has length \(1/\sqrt2\), integration
gives the claimed bound at some interior point. Transitivity
proves the assertion for every oblique film.
\end{proof}

All regular films have zero mean curvature. At a nonflat point
their principal curvatures include both signs and sum to zero. By
the Gauss equation the sectional curvatures of principal planes are
the pairwise products. At least one is negative and another
nonnegative. A curved film thus cannot have constant sectional curvature.

\section{A variational problem on one film}\label{sec:film}

The two ends are planar and the other twenty-four films are
congruent. The volume constraint eliminates the area of the ends,
leaving an integral over one oblique film. This reduction holds for
every admissible deformation, even before stationarity is imposed.
Only the subsequent description by a height function requires a
graph assumption.

\subsection{Pairing the fluxes}
For a chamber \(E\in\cA\), let \(F=F(\mb0,\mb b)\) be its film facing
the reference neighbor \(\mb b\). Denote the areas of one end and
one oblique film and the signed projected area of the latter by
\[
 \aend(E)=\cH^3(F(\mb0,\mb e_1)),\qquad
 \aobl(E)=\cH^3(F),\qquad
 \apr(E)=\int_F\mb n\cdot\nv\dA .
\]
Here \(\nv\) points out of the chamber \(E\), and
\(\mb n=\mb b/|\mb b|\) is the normal to the original facet.
Projection onto its plane counts multiplicity, with opposite signs
where the orientation reverses. For the seed cell \(C\) we have
\(\apr(C)=\aobl(C)\).

\begin{samepage}
\begin{proposition}\label{prop:reduction}
For every admissible chamber \(E\) the pyramid identities
\eqref{eq:pyramid} take the form
\begin{equation}\label{eq:pair}
 P(E)=2\aend(E)+24\aobl(E),\qquad
 4=\aend(E)+12|\mb b|\apr(E).
\end{equation}
Consequently
\begin{equation}\label{eq:single}
 P(E)=8+24\bigl(\aobl(E)-|\mb b|\apr(E)\bigr)
     =8+24\int_F(1-\mb b\cdot\nv)\dA .
\end{equation}
\end{proposition}
\end{samepage}

\begin{proof}
The perimeter is the area of the boundary by
Section~\ref{sec:exist}. Counting the two film orbits gives the
first equation. For the second, apply Gauss--Green in the eight lifted chambers using the field
\(\mb x-\mb p\) in the chamber \(E_{\mb p}\) \cite{Maggi}. Each flux is four
by unit volume. Pair every common film with its other side, translating
by a period when necessary. A simultaneous translation of point and
site does not change their difference. The two integrands add to
\[
 ((\mb x-\mb p)-(\mb x-\mb q))\cdot\nv_{\mb p\mb q}
    =(\mb q-\mb p)\cdot\nv_{\mb p\mb q},
\]
where \(\nv_{\mb p\mb q}\) points from \(E_{\mb p}\) to \(E_{\mb q}\).
The paired expression is invariant under exchanging the labels.
Each end displacement is its unit normal. Each oblique contribution
is congruent to \(\int_F\mb b\cdot\nv\dA=|\mb b|\apr(E)\).
Dividing the total by eight gives one end and twelve oblique films
per cell, with each interface counted once. Eliminating the end area
gives \eqref{eq:single}.
\end{proof}

The two terms that compete when the film bends can now be seen
separately. Since \(|\nv-\mb n|^2=2(1-\nv\cdot\mb n)\) and
\(\aend(C)=1/2\), subtracting the seed identities in
\eqref{eq:pair} gives
\begin{equation}\label{eq:tiltcost}
 P(E)-P(C)=
 2\left(1-\frac1{|\mb b|}\right)\left(\aend(E)-\frac12\right)
 +12\int_F|\nv-\mb n|^2\dA .
\end{equation}
Thus every strict improvement shrinks the ends. The saving in
their area must more than offset the change in normals. If instead
the tension of each end is \(1/|\mb b|=\sqrt{2/3}\) and the
oblique films retain unit tension, only the integral remains in
the difference of the weighted perimeters. The seed minimizes
this weighted perimeter in \(\cA\).

\subsection{One orthonormal frame}
To write the oblique film \(F\) as a height graph, choose three
orthonormal directions in the plane of the original facet. Let
\(U\) be the \(4\times3\) matrix with columns
\[
 \mb u_1=\frac{\mb e_1-\mb e_3}{\sqrt2},\qquad
 \mb u_2=\frac{\mb e_1-\mb e_2+\mb e_3}{\sqrt3},\qquad
 \mb u_3=\mb e_4 .
\]
The fourth direction is the seed normal \(\mb n\). Center this
orthonormal frame at \(\mb b/2\), halfway to the reference neighbor.
This is also the midpoint of the segment in
Proposition~\ref{prop:rotation}. The coordinates
\(\xv=(\xi_1,\xi_2,\xi_3)^T\) in the plane and the height \(z\)
are given by
\begin{equation}\label{eq:frame}
 \begin{pmatrix}\xv\\ z\end{pmatrix}
    =[U\ \mb n]^T(\mb x-\tfrac12\mb b),\qquad
 \mb x=\tfrac12\mb b+U\xv+z\mb n .
\end{equation}
Thus \(z\) is signed distance from the seed plane and \(\xi_1\)
on the segment is signed arc length increasing toward \(\mb x_+\).

Suppose \(F\) is the graph of a Lipschitz function \(z=h(\xv)\)
on \(\Omega\subset\R^3\) with \(\nv\cdot\mb n>0\) almost
everywhere. Then
\[
 \nv=\frac{\mb n-U\nabla h}{\sqrt{1+|\nabla h|^2}},\qquad
 \apr(E)=|\Omega|.
\]
The objective is \(P(E)=8+24\mathcal J(\Omega,h)\), where
\begin{equation}\label{eq:graph}
 \mathcal J(\Omega,h)=\int_\Omega
   \left(\sqrt{1+|\nabla h|^2}-\sqrt{\frac32}\right)\dd\xv .
\end{equation}
Both the domain and the height vary. The negative term accounts for
the change in area of the ends. Allowing arbitrary domains would
make the infimum \(-\infty\) even with \(h=0\).

The admissible pairs \((\Omega,h)\) are those induced by equivariant
deformations of the whole tiling. The matching conditions below
are necessary. We have no converse extending every matched graph to
such a deformation, and Theorem~\ref{thm:ambient} does not guarantee
that a minimizing film is a graph.

At a stationary film the interior equation is
\begin{equation}\label{eq:min}
 \diver\left(\frac{\nabla h}{\sqrt{1+|\nabla h|^2}}\right)=0 .
\end{equation}
For fixed domain and fixed trace, convexity of the area integrand
makes a smooth solution minimizing among graphs with those data.
The locations of the physical traces remain unknown.

\subsection{Symmetry cuts and physical traces}\label{sec:bound}
The symmetries that preserve the film \(F\) give two convenient
cuts through its interior. In the frame \eqref{eq:frame} the
site exchange \(\sigma\) reverses \(\xi_2,z\), and the mirror
reflection \(\rho_4\) reverses \(\xi_3\). The domain \(\Omega\)
is invariant under both coordinate reflections, and
\begin{equation}\label{eq:odd}
 h(\xi_1,-\xi_2,\xi_3)=-h(\xi_1,\xi_2,\xi_3),\qquad
 h(\xi_1,\xi_2,-\xi_3)=h(\xi_1,\xi_2,\xi_3).
\end{equation}
One may integrate over \(\xi_2,\xi_3\ge0\) and multiply by four.
At \(\xi_2=0\) the height vanishes and the transverse slope is free.
At \(\xi_3=0\) a differentiable graph satisfies \(\partial_3h=0\),
so the film meets the mirror \(x_4=0\) orthogonally. Away from the
physical boundary both are interior cuts.

The actual boundary of \(F\) has nine pieces, corresponding to
the nine faces of the original oblique facet in
Figure~\ref{fig:facets}. Each is a triple sheet. Since two of its
sites are the origin and the reference neighbor \(\mb b\), the
third site specifies the sheet. For example, the coordinate cycle
\(\tau\) of \eqref{eq:cellmaps} gives two of the kite sheets,
\[
 Y_\pm=Y(\mb0,\mb b,\tau^{\pm1}\mb b).
\]
Table~\ref{tab:traces} separates the positions required by symmetry
from the angle laws at regular stationary junctions.

\begin{table}[htbp]
\centering
\caption{The nine physical traces of \(F\). The last row includes
the three listed sites and their images under \(\rho_4\).}
\label{tab:traces}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lllc@{}}
\toprule
Trace & Third site & Position or matching & Angle condition\\
\midrule
Pentagon & \(\mb e_1\) & \(x_1=1/2\) & \(\nu_1=1/2\)\\
Pentagon & \(\sigma\mb e_1\) & \(x_3=0\) & \(\nu_3=1/2\)\\
Rhombus & \(\kappa\mb b\) & In \(\Fix(\sigma\kappa)\) & \(2\pi/3\) by symmetry\\
Six kites & \(\tau\mb b,\tau^{-1}\mb b,\sigma\tau^{-1}\mb b\)
 & \(Y_+=\tau Y_-=\sigma\tau Y_-\) & \eqref{eq:force} and images\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Pentagons.}
The traces slide in end planes of \(E\) and \(E_{\mb b}\), respectively.
At the first contact the normals of \(E\) are \(\nv,\mb e_1\).
At the second the outward normals of \(E_{\mb b}\) are
\(-\nv,-\mb e_3\). Their scalar products are \(1/2\) by
\eqref{eq:120}. Thus the tangent hyperplanes meet at an acute angle
of \(\pi/3\), while the chamber sectors have angle \(2\pi/3\).

\paragraph{Rhombus.}
The order-three map \(\sigma\kappa\) cycles the chambers and fixes
the seed junction pointwise. The trace therefore stays in its fixed
plane
\[
 x_1+x_2=\tfrac12,\quad x_3-x_1=\tfrac12,
 \qquad\text{or equivalently}\qquad
 \xi_1=-1/(2\sqrt2),\quad z=0 .
\]
The outline can move in this plane. Rotation by \(2\pi/3\) in
the normal two-plane enforces equal sectors. No vanishing condition
on \(\partial_1h\) follows.

\paragraph{Kites.}
On the kite \(Y_+\), the three incident chambers have labels
\(\mb0,\mb b,\tau\mb b\). Their three pairwise interfaces are
\(F,\tau F,\sigma\tau F\). Indeed, \(\tau\) takes the labels of
\(Y_-\) to those of \(Y_+\), while \(\sigma\) fixes \(\tau\mb b\)
and exchanges \(\mb0,\mb b\). Hence \(Y_+=\tau Y_-=\sigma\tau Y_-\)
as sets, allowing reparameterization. The traces must coincide
before any question of angles arises.

At stationarity the three films must also balance. If
\(\etav_\pm\) are the outward conormals of \(F\) on \(Y_\pm\), equation~\eqref{eq:120} becomes
\begin{equation}\label{eq:force}
 \etav_+(\mb x)+A_\tau\etav_-(\tau^{-1}\mb x)
       +A_{\sigma\tau}\etav_-(\tau^{-1}\sigma\mb x)=\mb0 .
\end{equation}
Geometrically the three copies of a junction point move together.
Their displacement is \((\mb v,\mb v,\mb v)\) in \((\R^4)^3\).
Equation~\eqref{eq:force} says that the triple of conormals is
orthogonal to this diagonal. The kite itself has no prescribed
supporting plane.

\subsection{Tilt on the symmetry plane}\label{sec:tilt}
Assume now that the graph is smooth and stationary.
The fixed plane of the site exchange \(\sigma\) has equations
\(x_2=1/2,\ x_1+x_3=1/2\). On the part of this plane inside the
film, the height vanishes by odd symmetry. What remains unknown
there is the tilt of the film as it leaves the plane. For
\((\xi_1,0,\xi_3)\in\Omega\), define the slope and angle by
\[
 f(\xi_1,\xi_3)=\partial_2 h(\xi_1,0,\xi_3),\qquad
 \theta=\arctan f .
\]
Both are even in \(\xi_3\). The transverse unit tangent and the
film normal are
\[
 \mb u_{\theta}=\cos\theta\,\mb u_2+\sin\theta\,\mb n,\qquad
 \nv=\cos\theta\,\mb n-\sin\theta\,\mb u_2 .
\]
Differentiating \(\nv\) in the two plane directions gives
\(-(\partial_1\theta)\mb u_{\theta}\) and
\(-(\partial_3\theta)\mb u_{\theta}\). The second fundamental form
vanishes on pairs of vectors tangent to the plane. Its last diagonal
entry vanishes by minimality. The principal curvatures there are
\(-|\nabla_{13}\theta|,0,|\nabla_{13}\theta|\), where the subscript
restricts differentiation to \(\xi_1,\xi_3\).
By \eqref{eq:ends} the limiting slopes at \(\mb x_\pm\) are
\[
 f(-1/(2\sqrt2),0)=0,\qquad f(1/(2\sqrt2),0)=2\sqrt2-3 .
\]

\begin{remark}[Local analytic representation]
The symmetry plane is noncharacteristic for \eqref{eq:min}.
After clearing denominators the coefficient of \(\partial_{22}h\)
is \(1+(\partial_1h)^2+(\partial_3h)^2>0\). Thus for analytic
\(f\) the data \(h=0,\ \partial_2 h=f\) on the cut determine a
unique local analytic solution by Cauchy--Kowalevski
\cite[\S4.6]{Evans}. The variational problem itself must
determine \(f\). In dimension three Kelvin
\cite[\S\S16--17]{Kelvin} gave a first approximation and Huff
\cite{Huff} studied the related films by Weierstrass representation.
\end{remark}

\section{Perimeter bounds and numerical results}\label{sec:numeric}

\subsection{Bounds for the infimum over deformations}

The seed has perimeter \(6.715476\ldots\). We first bound the
improvement possible under equivariant bi-Lipschitz deformations.
The two bounds use independent calculations with integers.

\begin{theorem}\label{thm:bounds}
The infimum over deformations satisfies
\[
 6.60393122762<
 \frac{68-28\sqrt{2/3}}{5(3-2\sqrt{2/3})}
 \le m_\infty\le m(13)<6.70467485656 .
\]
\end{theorem}

\begin{proof}
For the lower bound we use a flux inequality on the mirror box.
For a finite-perimeter chamber \(E\) in the closure, extend
\(\aend(E)\) to mean the area of its contact with one prescribed
end neighbor. Write \(\anew(E)\) for the total area on \(E\) of contacts
with sites outside the original list of \(26\) neighbors.
Appendix~\ref{app:flux} proves
\begin{equation}\label{eq:fluxbound}
 P(E)+\aend(E)+\tfrac13\anew(E)\geq34/5.
\end{equation}
For \(E\in\cA\) we have \(\anew(E)=0\). On the other hand, dropping the
integral in \eqref{eq:tiltcost} gives, with \(s=1/|\mb b|=\sqrt{2/3}\),
\[
 P(E)\geq8s+2(1-s)\aend(E).
\]
Substitution of \(\aend(E)\geq34/5-P(E)\) gives the lower bound.

For the upper bound, Appendix~\ref{app:trial} constructs a
piecewise affine map \(\Phi\) with rational vertex coordinates.
The displacement \(\Phi-\mathrm{id}\) has Lipschitz constant less
than \(12/13\), so \(\Phi(C)\in\cA_{13}\). Its perimeter lies
strictly between \(6.70467485655\) and \(6.70467485656\).
\end{proof}

The lower bound uses the original incidences. New contacts in
the closure contribute to \eqref{eq:fluxbound}, so the same
argument gives no such bound for \(m_{\mathrm{cl}}\).
For limits of minimizing sequences in \(\cA\) we can say more
about the end areas.

\begin{proposition}\label{prop:limits}
Suppose \(E_j\in\cA\), \(P(E_j)\to m_\infty\), and
\(|E_j\mathbin{\triangle} E|\to0\). Then each end satisfies
\[
 \aend(E)\geq\frac{34}5-m_\infty
       +\frac23\bigl(m_\infty-P(E)\bigr)>0.09532514344.
\]
If \(P(E)=m_\infty\), the partition is stationary and its contacts
are exactly the original \(26\) per chamber.
\end{proposition}

\begin{proof}
We first show that every new contact costs at least its area in
lost perimeter. With \(\anew(E)\) as in \eqref{eq:fluxbound}, we claim
\[
 P(E)+\anew(E)\leq\liminf_j P(E_j).
\]
Give distinct labels distance one if they were neighbors in the
seed and distance two otherwise. This is a metric. Fix a label
\(\mb p\) and assign to each point the distance of its chamber
label from \(\mb p\). These functions converge in \(L^1_{\rm loc}\)
by the labeled convergence in Theorem~\ref{thm:ambient}.
Their variation measures for the approximating partitions are
bounded by the interface measures, since each jump is at most one.

Take a weak limit of the interface measures along a subsequence.
Local lower semicontinuity of variation gives the same domination
in the limit, for each choice of \(\mb p\). On an interface with
one label \(\mb p\), the jump is exactly the distance between its
two labels. Restricting to these pairwise disjoint interfaces up
to null sets and summing proves domination of the interface measure
with weight two on new contacts. The mass of this weighted measure
in a period is \(4(P(E)+\anew(E))\) by \eqref{eq:period}. Choose a translate
of a fundamental region whose boundary has zero limiting mass.
The claim follows. Combining it with \eqref{eq:fluxbound} gives
the estimate on the ends.

If \(P(E)=m_\infty\), then \(\anew(E)=0\). The oblique contacts persist
by Theorem~\ref{thm:persist}. To check stationarity, use the
averaged field \(\mb w\) in the proof of \eqref{eq:almost}.
The first variations of the approximating partitions tend to
zero. The same Jacobian bound and lower semicontinuity under the
fixed maps \(\mathrm{id}\pm t\mb w\) give
\[
 \cI\bigl((\mathrm{id}\pm t\mb w)\cE\bigr)
 \leq 4m_\infty(1+3t^2).
\]
There is equality at zero, so the first variation vanishes.
Lemma~\ref{lem:average} finishes the proof.
\end{proof}

\subsection{Minimizing the total area in the mirror box}

We turn to two numerical minimizations. Both give perimeters near
\(6.7048\), slightly above the rigorous upper bound.

The first calculation sums the film areas in the mirror box \(B\)
using Gram determinants. The second uses the one-film formula
\eqref{eq:single}. They share the triangulation of the seed and
the symmetry constraints. We compare the two formulas on the same
mesh and the results of minimizing them from different starting
points.

Return to the original box \(B=[0,1]^4\), with the eight sites
of Table~\ref{tab:dom}. Brakke's Surface Evolver
\cite{Brakke,Software}, version 2.70, represents films in \(\R^4\)
by tetrahedra in its simplex model. This model does not implement
periodic or symmetry identifications across the boundary, so we
used the mirror symmetries of the box.

An interior film gets weight one and a film on a wall gets weight
\(1/2\), since two boxes share it. The area per box is \(P(E)/2\)
by \eqref{eq:period}. The eight equal fragment volumes follow
from symmetry as in Section~\ref{sec:contacts}, so we used no
separate Evolver body constraints.

The initial mesh in the box \(B\) has \(1{,}056\) tetrahedra. Midpoint
subdivision replaces each tetrahedron by eight, choosing the
diagonal of the central octahedron consistently under \(G_B\).
The first three Evolver runs in Table~\ref{tab:runs} start from
separate seed meshes. We continued the twice-refined run for another
\(1{,}600\) steps, subdivided its moved mesh and took \(160\)
Evolver steps. We then minimized total area for \(120\) iterations
of limited-memory BFGS (L-BFGS) \cite{LBFGS} in Python. Coordinate displacements
are identified up to sign by \(G_B\), and each tetrahedron orbit
contributes with its multiplicity.

\begin{table}[htbp]
\centering
\caption{Perimeter and maximum angular errors in radians. The targets
are \(2\pi/3\) at triple sheets and \(\arccos(-1/3)\) at four-cell
lines. Tetrahedra are counted in the box except in the last two
rows, which count one half-film. The ratio is the minimum projected
volume relative to the corresponding seed tetrahedron.}
\label{tab:runs}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrlrrrr@{}}
\toprule
Stage & Tetrahedra & Objective & \(P\) & Triple & Four-cell & Ratio\\
\midrule
Voronoi seed & \(1{,}056\) & --- & 6.7154761 & 0.2061 & 0.3037 & 1\\
Evolver 100 & \(1{,}056\) & Total & 6.7078639 & 0.1125 & 0.1692 & ---\\
Evolver 200 & \(8{,}448\) & Total & 6.7063570 & 0.0895 & 0.1342 & ---\\
Evolver 1,600 & \(67{,}584\) & Total & 6.7052740 & 0.0711 & 0.1055 & ---\\
Further 1,600 & \(67{,}584\) & Total & 6.7052528 & 0.0698 & 0.1045 & ---\\
After refinement, 160 & \(540{,}672\) & Total & 6.7048444 & 0.0567 & 0.0868 & ---\\
L-BFGS 120 & \(540{,}672\) & Total & 6.7047830 & 0.0547 & 0.0688 & 0.0990\\
Angle projection & \(679{,}680\) & Angles & 6.7048210 & \(<10^{-13}\) & \(<2\times10^{-13}\) & ---\\
Evolver 1 step & \(679{,}680\) & Total & 6.7048092 & 0.0261 & 0.0348 & ---\\
\midrule
L-BFGS 100 & \(14{,}336\) & One film & 6.7048307 & 0.0610 & 0.0773 & 0.1772\\
L-BFGS 160 & \(14{,}336\) & One film & 6.7048107 & 0.0913 & 0.0749 & 0.0104\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What the angle projection enforces}
The mesh represents a triple sheet by triangles and a four-cell
line by segments. For each triangle we measured the three sector
angles in its normal plane. For each segment we measured the six
pairwise angles between the four incident sheets in its normal
three-space. After minimization of the total area the triple angles ranged from
\(2.06703\) to \(2.14913\) radians. The perimeter was about
\(0.333\%\) below that of the regular \(24\)-cell.

Can we impose the correct angles directly? To adjust neighboring
junctions separately, we inserted centroids in triangles of triple
sheets touching four-cell segments and in oblique tetrahedra
touching those triangles. These subdivisions left the geometry
unchanged. We took eight descent steps with linearized angle
constraints followed by four projection passes, penalizing the
integrated squared gradient of the displacement on each tetrahedron.

After projection the maximum angular error was below
\(10^{-13}\) radians on \(24{,}064\) triple-sheet triangles and
below \(2\times10^{-13}\) radians on \(704\) four-cell segments.
One Evolver step without angle constraints reduced the perimeter from \(6.7048210\)
to \(6.7048092\) and moved the triple angles into the range
\(2.08135\) to \(2.12049\) radians. Thus even the mesh with
the prescribed junction angles had a direction of decreasing area.

\subsection{Checks at a common geometry}
The numerical code generates the box group \(G_B\) using the
cycle \(\tau\) of \eqref{eq:generators}, the conjugate
\(\tau\sigma\tau^{-1}\), and the fourth power \((\tau\sigma)^4\).
The conjugate swaps the first two coordinates and complements
the fourth. The fourth power complements all coordinates.
We checked mesh connectivity, the chambers incident to each film,
wall constraints, weights, and all \(48\) box symmetries. For the
meshes before and after angle projection, the largest
coordinate discrepancy was \(8.22\times10^{-15}\). All eight cell
volumes reconstructed from oriented cones differed from one by less
than \(3\times10^{-16}\). These tests concern preservation of the
imposed symmetry. Stability under symmetry-breaking perturbations
remains open.

For each chamber reconstructed from a saved mesh, the sum of
the film areas in \eqref{eq:pair} agreed with the one-film
formula \eqref{eq:single} within \(3\times10^{-15}\).

We then compared the two area implementations and their derivatives
in the same \(6{,}795\) free signed coordinates. We pulled the film
gradient back through \eqref{eq:frame} and \eqref{eq:framechange} before
summing over orbits. On the seed after three subdivisions and
on the mesh obtained by minimizing total area, respectively,
the absolute perimeter differences were
\(1.07\times10^{-14}\) and \(2.66\times10^{-15}\). The largest
componentwise gradient differences were \(2.62\times10^{-15}\)
and \(7.23\times10^{-15}\).

\begin{samepage}
\subsection{Independent minimization of the one-film functional}
We generated the seed and subdivided it three times without
reading Evolver output or saved vertices. The half \(\xi_3\ge0\)
of the film \(F\) facing \(\mb b\) contains \(14{,}336\)
tetrahedra. Each of the \(24\) oblique films has two such
halves, giving multiplicity \(48\) in \eqref{eq:single}.\par
\end{samepage}

Write the three edge rows of a tetrahedron in
the coordinates \((\xv,z)\) as \([M\mid\mb z]\), with positive
projected orientation at the seed. Put
\(\delta=\det M\), \(\mb w=\adj(M)\mb z\).
Its signed projected volume is \(\delta/6\), and the sum of squares
of the maximal minors gives volume \(\sqrt{\delta^2+|\mb w|^2}/6\).
The objective is consequently
\[
 8+8\sum_{\text{half-film tetrahedra}}
           \left(\sqrt{\delta^2+|\mb w|^2}-\sqrt{3/2}\,\delta\right).
\]
We differentiated these minors and used L-BFGS without
angle constraints. Coning the moved end boundaries to their axial
centers then gave a full mesh on which we recomputed perimeter,
volumes and angles.

After \(160\) L-BFGS iterations from the seed, the relative
difference from the result of minimizing total area was
\[
 \frac{|6.704810697229-6.704783035031|}{6.704783035031}
       \times100\%=0.00041257\ldots\%\simeq0.00041\%.
\]
The \(160\) Evolver steps after refinement belong to the other run.
The two runs measure the effect of different optimization
histories on the same discretization. From \(100\) to \(160\)
iterations, the two perimeters came closer together. At the
same time the maximum angular error at triple sheets rose from
\(0.0610\) to \(0.0913\) radians and the minimum projected
volume ratio fell from \(0.1772\) to \(0.0104\). Agreement in
perimeter alone gives no guarantee of injectivity or convergence.
Appendix~\ref{app:runs} gives the perimeters to twelve decimal
places and the weighted angular errors.

\section{Conclusion}
The Jenga tiling has smaller perimeter than the regular
\(24\)-cell honeycomb even before its facets bend. The rational
competitor improves the perimeter further. A minimizing sequence
with a common bi-Lipschitz bound would give a stationary deformation
preserving every incidence of the seed. The bound of \(13\) in
Theorem~\ref{thm:bounds} controls the trial map. We have no
uniform bound along a minimizing sequence.

Every minimizer over the closure gives a stationary partition
retaining all \(26\) original neighbors. Two questions remain.
Does \(m_{\mathrm{cl}}=m_\infty\)?
Is \(m_\infty\) attained by an equivariant bi-Lipschitz deformation?
Persistence of the contacts alone leaves open the topology of the
chambers and the regularity of their interfaces.

\appendix
\section{Face counts and the two vertex types}\label{app:faces}

\subsection{Exact enumeration}
We give the face counts for the reference cell \(C\) of
Lemma~\ref{lem:cell}. Expand the signs in \eqref{eq:cell} and
take each choice of four
of the \(26\) bounding planes with independent normals. Solve the
equalities, retain solutions satisfying all inequalities, and merge
duplicates. This enumerates the vertices since the active normals
there span \(\R^4\). Taking lexicographically least representatives
under \eqref{eq:parity} gives Table~\ref{tab:orbits}.

\begin{table}[htbp]
\centering
\caption{Vertex orbits of \(C\). The first column is scaled by twelve.}
\label{tab:orbits}
\begin{tabular}{@{}rccc@{}}
\toprule
\(12\mb x\) & Orbit size & Incident facets & Incident edges\\
\midrule
\((-6,-6,-3,0)^T\) &24&4&4\\
\((-6,-4,-4,-4)^T\)&16&4&4\\
\((-2,-8,-4,0)^T\)&24&4&4\\
\((0,-9,0,0)^T\)&6&4&4\\
\((0,-6,-6,-6)^T\)&8&6&8\\
\bottomrule
\end{tabular}
\end{table}

Two distinct facets sharing at least three vertices meet in a ridge,
since three extreme points cannot be collinear. Two distinct ridges
with two common vertices meet in an edge. This gives face numbers
\((78,172,120,26)\). The \(120\) ridges consist of \(36\) pentagons,
\(72\) kites and \(12\) rhombi. The central section \(x_1=0\)
is a tetrakis hexahedron with six axial vertices at distance \(3/4\)
and the eight exceptional vertices of the last orbit.

Each listed vertex \(\mb x\) has \(|\mb x|<1\). Every site
\(\mb p\) tied there with the origin satisfies
\(|\mb p|\le|\mb p-\mb x|+|\mb x|=2|\mb x|<2\).
It therefore suffices to check sites in this finite ball. Five
chambers meet at each of the \(70\) simple vertices and eight at
each remaining vertex. The dual cells are four-simplices and regular
\(16\)-cells, respectively.

Every ridge has three incident chambers. At \(24\) pentagons an end
and an oblique facet meet at angle \(\alpha\) of \eqref{eq:bad}.
At \(12\) pentagons two oblique facets meet at angle \(\beta\).
The quadrilateral ridges have equilateral dual triangles. Of the
\(172\) edges, \(96\) have length \(\sqrt{7/48}\), \(12\) have
length \(1/2\), and \(64\) have length \(1/\sqrt3\). Each is shared
by four chambers. Among the dual tetrahedra \(64\) are regular,
\(96\) have one short edge and \(12\) have two opposite short edges.
A short edge has length one and all other lengths are \(\sqrt{3/2}\).

\subsection{What the angle laws imply at a vertex}\label{app:vertices}
Theorem~\ref{thm:plateau} describes smooth films, triple sheets,
and four-cell lines. Stationarity alone does not classify isolated
vertices. For three-dimensional
piecewise linear cones in \(\R^4\) the stronger requirement of mass
minimality under Lipschitz maps leads to the corrected list of
Valfells \cite{Valfells,ValfellsCorr}, with five minimizers and two
further candidates left undecided there.

We can nevertheless describe the limiting normals for the two
vertex types just enumerated. Assume a stationary deformation
satisfying the hypotheses of Theorem~\ref{thm:plateau} on the
incident films and sheets. Suppose the tangent fan at the vertex
has flat sectors with the original incidences, and the film normals
have limits there.
Write \(\nv_{ij}\) for the limiting unit normal pointing from
chamber \(i\) to chamber \(j\). Rotating the conormals in
\eqref{eq:120} by a quarter turn in their common normal two-plane
and passing to the vertex gives
\(\nv_{ij}+\nv_{jk}+\nv_{ki}=\mb0\) around each dual triangle.
Here a dual vertex represents a chamber, a dual edge represents a
film, and a dual triangle represents a triple sheet. The dual
complex is the boundary of a four-simplex or a four-dimensional
cross-polytope. Both are simply connected. Summation along edge paths
therefore gives potential vectors \(\mb z_i\) with
\(\mb z_j-\mb z_i=\nv_{ij}\). These encode limiting normals and
need not agree with the original sites.

All dual edges now have length one. For five chambers this gives a
regular four-simplex. At an eight-chamber vertex, inversion in
the box center fixes the vertex and exchanges each label \(i\)
with its opposite \(i^*\). Equivariance gives
\(\nv_{i^*j^*}=-\nv_{ij}\). Hence \(\mb z_i+\mb z_{i^*}\)
is constant along every edge and therefore on the whole dual
graph. Translate the common midpoint to the origin and write
the four pairs as \(\pm\mb d_i\). For \(i\ne j\) we have
\(|\mb d_i+\mb d_j|=|\mb d_i-\mb d_j|=1\).
Squaring gives \(\mb d_i\perp\mb d_j\) and
\(|\mb d_i|^2+|\mb d_j|^2=1\). Thus each squared length is
\(1/2\), and the potentials form a regular \(16\)-cell.

\section{Verification of the bounds and numerical results}\label{sec:repro}

The version of this paper on \href{https://hexagonmath.org/}{hexagonmath.org}
includes the code, data, and instructions for running the checks.
The two checks for Theorem~\ref{thm:bounds} use only integer
and rational arithmetic.

\subsection{A flux bound in one mirror box}\label{app:flux}

\begin{proof}[Proof of \eqref{eq:fluxbound}]
In the construction frame, let \(\mb y\) range over \(B=[0,1]^4\)
and \(\mb p\) over the eight sites in \(B\).
To each label we assign a vector field of divergence \(17/5\).
Integrating over the eight fragments will bound the perimeter
from below.

Put \(\mb z=2\mb y-\one\). The signs and order of the absolute
coordinates of \(\mb z\) divide \(B\) into \(2^4\,4!=384\)
simplices. On each simplex the field of label \(\mb p\) has the form
\[
 \mb v_{\mb p}(\mb y)=\frac{17}{40}
   \left(\mb z+\frac{\mb c_{\mb p}}{5000}\right).
\]
The integer vector \(\mb c_{\mb p}\) depends on the simplex.
The data specify all eight vectors on each of the eight simplices
with \(z_1\geq |z_2|\geq |z_3|\geq |z_4|\).
The box group acts by signed permutations in the centered frame.
The program transports the vectors and labels by the group and
checks that each simplex occurs exactly once.

The following are the inequalities and matching conditions verified
by the program.
\begin{enumerate}
\item For each label the normal component agrees on both sides
of each of the \(768\) internal faces.
\item The norm of the difference of two fields on a simplex is at
most one for nonopposite sites and at most \(4/3\) for sites opposite
about the box center.
\item On an outer wall, the outward normal component is at most
\(0,3/4,2/3\) when the distance of the site from that wall is
\(0,1/2,1\), respectively.
\end{enumerate}
The linear parts are common to all fields. Thus the jumps and
pairwise differences are constant, and the normal component on
each outer face is constant. The tests reduce to integer comparisons,
including \(10{,}752\) bounds for pairs and \(3{,}072\) for outer faces.

Apply Gauss--Green to each labeled fragment in each simplex and
sum. The total divergence integral is \(17/5\). On a subdivision
face, matching of normal components allows us to evaluate both
traces using the fields from the same simplex. Hence an interface
there satisfies the same bound as in the interior.

Inside \(B\), nonopposite pairs are original oblique neighbors
by Lemma~\ref{lem:cell} and box symmetry. Opposite sites share
only the box center in the seed. On a wall, reflection gives the
label on the other side from the interior trace. A site on the
wall continues through it. A site at distance \(1/2\) meets its
end neighbor, and one at distance one meets a new neighbor.

Count only half the area of each wall interface in a box.
The flux bounds therefore assign weights \(1,3/2,4/3\) to
oblique, end and new contacts, respectively. Eight boxes make
a period of area \(4P(E)\). Twice the weighted area of one box
is thus the weighted perimeter of one chamber. The two ends of
area \(\aend(E)\) each contribute an extra half of their area,
and the new contacts of total area \(\anew(E)\) an extra third. Doubling
the divergence integral gives \eqref{eq:fluxbound}.
\end{proof}

\subsection{A rational piecewise affine competitor}\label{app:trial}

For the upper bound in Theorem~\ref{thm:bounds}, we triangulate
the seed cell directly from \eqref{eq:cell} and prescribe rational
displacements at the nodes of the triangulation.

\paragraph{Subdivision.}
In each facet take a flag consisting of a vertex, an edge, a
ridge and the facet, each contained in the next. Their vertex
averages, in that order, span a tetrahedron. For barycentric
coordinates \(\lambda_0,\ldots,\lambda_3\) on this tetrahedron put
\[
 z_i=8\sum_{j=i}^3\lambda_j\quad(1\leq i\leq3),\qquad
 8\geq z_1\geq z_2\geq z_3\geq0.
\]
Subdivide by the integer grid and order the fractional parts
in each grid cube. This gives \(8^3\) tetrahedra per flag.
Setting a barycentric coordinate to zero equates consecutive
tail sums or fixes an endpoint. The subdivisions therefore agree
on common faces. Symmetries preserve the flag order.
Cone each resulting tetrahedron to the site of its chamber.

\paragraph{Displacements.}
Keep every site fixed. On one end and the oblique facet facing
\(\mb b\) there are \(61{,}440\) and \(38{,}912\) tetrahedra,
respectively, with \(19{,}665\) distinct nodes in their union.
The displacement table gives one representative of each node orbit.
In each row the first four integers are the coordinates of
\(5760\mb x\) for a seed node \(\mb x\), and the last four are
the coordinates of \(2^{30}\mb d\) for its displacement \(\mb d\).
Assign \(A_\gamma\mb d\) at \(\gamma\mb x\) and extend affinely.
For each of the \(2{,}237\) rows the program generates all \(384\)
images modulo \(\Gamma\) and checks consistency on every return
to the two facets, including returns by stabilizers. It checks
that every node is reached. Any conflict elsewhere would give
one on these facets by symmetry. This defines a continuous
equivariant map \(\Phi\).

\paragraph{Invertibility.}
On a cone with site at the origin, let \(X\) have as rows the
transposes of its four other vertices, and let \(D\) have the
corresponding displacements as rows. Then \(X^{-1}D\) is the
transpose of the derivative of \(\Phi-\mathrm{id}\).
Replacing column \(i\) of \(X\) by column \(j\) of \(D\) gives a
matrix \(X_{ij}\). On all \(100{,}352\) cones the program verifies
\[
 13^2\sum_{i,j=1}^4(\det X_{ij})^2<12^2(\det X)^2 .
\]
By Cramer's rule the Frobenius norm of the displacement derivative
is less than \(12/13\). Symmetry gives this bound on all cones.
Subdividing a line segment at their faces gives the same Lipschitz
bound globally, with a strict bound since there are finitely many
pieces modulo periods. The contraction principle applied to
\(\mb x\mapsto\mb y-(\Phi(\mb x)-\mb x)\) gives a unique preimage
of every \(\mb y\). The inverse has Lipschitz constant at most
\(13\), as claimed.

\paragraph{Volume and perimeter.}
The program also checks every cone orientation and sums the
absolute determinants divided by \(24\), obtaining volume one
before and after the deformation. Use multiplicities two and
twenty-four for the two facets. Scale the displaced coordinates
to integers by \(q=\operatorname{lcm}(5760,2^{30})\).
If \(g\) is the Gram determinant of the three scaled edges from
one vertex of a boundary tetrahedron, its area is
\(\sqrt g/(6q^3)\). Replacing \(\sqrt g\) by its integer part
and by the next integer bounds each summand. Rational comparison
of the two sums gives the interval in the proof of
Theorem~\ref{thm:bounds}.

\subsection{Numerical minimizations}\label{app:runs}

Table~\ref{tab:rms} records the additional digits needed to compare
runs. For each junction element we average the squared deviations
of its three or six angles from the targets in
Theorem~\ref{thm:plateau}. We weight these averages by triangle
area or segment length, including mirror multiplicities, and take
the square root of the weighted mean. Both tables give angular
errors in radians.

\begin{table}[htbp]
\centering
\caption{Perimeters and root mean square angular errors in radians.
The last two rows start anew at the seed.}
\label{tab:rms}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Stage & \(P\) & Triple & Four-cell\\
\midrule
Voronoi seed & 6.715476066494 & 0.0856871 & 0.1016899\\
Evolver 100 & 6.707863850788 & 0.0486781 & 0.0652729\\
Evolver 200 & 6.706357038718 & 0.0334029 & 0.0496475\\
Evolver 1,600 & 6.705273978331 & 0.0200935 & 0.0334014\\
Further 1,600 & 6.705252814164 & 0.0198789 & 0.0330755\\
After refinement, 160 & 6.704844427573 & 0.0122700 & 0.0232817\\
L-BFGS 120 (total area) & 6.704783035031 & 0.0092685 & 0.0194965\\
Angle projection & 6.704821022360 & \(<3\times10^{-14}\) & \(<3\times10^{-14}\)\\
Evolver 1 step & 6.704809173494 & 0.0018767 & 0.0073912\\
\midrule
L-BFGS 100 (one film) & 6.704830719905 & 0.0122043 & 0.0206607\\
L-BFGS 160 (one film) & 6.704810697229 & 0.0111714 & 0.0195145\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reconstruction from saved coordinates.}
The areas \((\aend,\aobl,\apr)\) in \eqref{eq:pair}--\eqref{eq:single}
are, to nine decimal places,
\[
\begin{array}{ll}
 \text{Total area minimization}&(0.442018054,\ 0.242531122,\ 0.242090008),\\
 \text{Angle projection}&(0.440755658,\ 0.242637904,\ 0.242175903).
\end{array}
\]
The ends stayed in their exact planes. Integrating squared orthogonal
distance over each tetrahedron, we fitted each oblique film to its
own affine hyperplane. All \(24\) films gave the same root mean
square distance in each mesh, \(0.00388126\) after area minimization and
\(0.00393622\) after projection. Kite vertices matched to within
\(3\times10^{-15}\), and the rhombic plane residual was below
\(3\times10^{-16}\).

\paragraph{Independent check of the seed volume.}
We enumerated the faces of the seed cell using integer determinants
and rational arithmetic. A second dissection verifies the pyramid
volumes. For each flag of an edge with endpoints
\(\mb v_1,\mb v_2\), a ridge with vertex barycenter \(\mb r\)
and a facet with vertex barycenter \(\mb q\), the corresponding
simplex has volume \(|\det[\mb v_1\ \mb v_2\ \mb r\ \mb q]|/24\).
Summation gives \(1/16\) per end pyramid and \(7/192\) per oblique
pyramid.

\paragraph{Derivative check.}
We checked the derivative of the one-film formula on the seed after
three subdivisions and on the mesh after total area minimization.
In each case we used the tetrahedra shared by the fragments at
\((1/2,0,0,0)^T\) and \((0,1,1/2,0)^T\)
in construction coordinates.
These sites become \(\mb0\) and \(\mb b\) in the cell frame.
We oriented the tetrahedra to have positive projected volume at the
seed and kept this orientation on the moved mesh.
Let \(\mb v\) collect the \(6{,}795\)
free signed displacements in the box, and let \(J\) be the linear
map taking them to displacements of these tetrahedra in the film
frame. It repeats shared vertices, applies the orbit signs, and
changes coordinates by \eqref{eq:framechange} and \eqref{eq:frame}.
Let \(\mb g\) be the gradient of the one-film functional with
respect to the vertex coordinates of these tetrahedra in the film
frame. We compared \(J^T\mb g\) with the gradient of total area
with respect to \(\mb v\) at zero displacement on each mesh.
The transpose undoes the frame change and sums signed contributions
over each orbit. The largest absolute components of the
full gradient were \(1.00\times10^{-2}\) and \(3.30\times10^{-4}\),
respectively. These magnitudes depend on the mesh and coordinate
scaling.

\section{Persistence of the original neighbors}\label{app:persist}

We prove Theorem~\ref{thm:persist} in the construction coordinates
\(\mb y\) of Section~\ref{sec:domino}. The reference site is now
\(\mb e_1/2\). The origin is a grid vertex, the center of the
end facing \(-\mb e_1/2\).

For the oblique contacts it suffices to work in the mirror box
\(B=[0,1]^4\). The end lies in a mirror plane and extends across
several boxes. We estimate its area near the grid vertex in two
steps. First, symmetry gives a lower bound for the interface
density at the box center. The total area available in a period
then bounds the density at the grid vertex from above. Second,
we remove a thin strip along the mirror plane and slice it by
two-spheres. This gives a lower bound for the density at the grid
vertex in terms of the fraction of the wall occupied by the end.
Together the bounds force this fraction to stay positive.

\subsection{Oblique contacts}

Take a chamber of finite perimeter in the closure and its labeled
partition. In the open box \(B^\circ\) each of the eight fragments
has volume \(1/8\) by Section~\ref{sec:contacts}. Let \(D\) be the
union of the fragments at the reference site and its opposite
about the box center.

Write \(P(D;B^\circ)\) for the perimeter counted only inside the
open box. Put \(u=\chi_D\) and denote its distributional derivative
in direction \(\mb e_i\) by \(D_i u\). Then
\[
 \frac38
 =2|D|(1-|D|)
 =\int_{B^\circ\times B^\circ}|u(\mb y)-u(\mb z)|
                  \dd\mb y\,\dd\mb z
 \leq\sum_{i=1}^4\int_{B^\circ}2y_i(1-y_i)\dd|D_i u|
 \leq P(D;B^\circ).
\]
For the first inequality, change coordinates one at a time and
apply the triangle inequality. On a line parallel to the \(i\)th
axis, a jump at \(t\) separates a fraction \(2t(1-t)\) of ordered
pairs of points. Integration over the other coordinates gives the
bound by slicing \cite[Ch.~18]{Maggi}. For the last inequality use
\(2t(1-t)\leq1/2\) and \(\sum_i|\nu_i|\leq2\) for a unit normal
in \(\R^4\).

The relative perimeter consists of twelve contributions, one for
each of the two sites paired with one of the other six. Consider
the six maps in \eqref{eq:parity} with positive transverse signs.
In construction coordinates they permute \(y_2,y_3,y_4\) and
replace \(y_1\) by \(1-y_1\) for odd permutations. They preserve
the box, fix both sites and permute the six partners transitively.
Inversion in the box center exchanges the two sites. Thus the
twelve contributions are equal, each at least \(1/32\).
The two sites of any contributing pair lie on a
common wall of \(B\), as one sees from Table~\ref{tab:dom}.
Reflection in that wall fixes both labels and gives a disjoint
portion of the same interface in the next open box. The area is
therefore at least \(1/16\). The site stabilizer carries this
bound to all \(24\) oblique neighbors.

\subsection{Density at a grid vertex}\label{app:density}

For the rest of the proof let \(E\) minimize perimeter over
\(\overline{\cA}^{\,L^1}\). In the partition \(\cE\) generated
by \(E\), let \(\mu\) measure the common reduced boundaries,
counting each interface once. By the
structure theorem for sets of finite perimeter these interfaces
are countably rectifiable \cite[Ch.~15]{Maggi}. With multiplicity
one and approximate tangent three-plane \(T\) at \(\mu\)-almost
every point, they define a rectifiable varifold. It is stationary
by Theorem~\ref{thm:ambient}(3). Indeed, periodizing compactly
supported test fields gives
\(\int\diver_T\mb v\dd\mu=0\) for every such field.

The stationary monotonicity identity
\cite[Ch.~4, (3.8)]{Simon} gives, for \(0<a<b\),
\begin{equation}\label{eq:monotone}
 \frac{\mu(B_b(\mb z))}{b^3}-\frac{\mu(B_a(\mb z))}{a^3}
 =\int_{B_b(\mb z)\setminus B_a(\mb z)}
 \frac{|\operatorname{proj}_{T^\perp}(\mb y-\mb z)|^2}
 {|\mb y-\mb z|^5}\dd\mu(\mb y).
\end{equation}
In particular, with \(\omega_3=4\pi/3\), the density
\[
 \Theta(\mb z)=\lim_{r\downarrow0}
             \frac{\mu(B_r(\mb z))}{\omega_3 r^3}
\]
exists at every point.

\paragraph{The box center.}
On almost every sphere of radius \(r<1/2\) about the box center
\(\mb c=\tfrac12\one\), the eight labels occupy equal areas by
symmetry. Slicing gives sets of finite perimeter on the sphere
whose reduced boundaries agree almost everywhere with the slices
of the reduced boundaries \cite[Theorem~3.7]{CPS}. A cap of area
fraction \(1/8\) on the unit three-sphere has angular radius \(a\)
given by
\[
 a-\sin a\cos a=\pi/8.
\]
Its boundary area is \(4\pi\sin^2a\). Spherical isoperimetry
\cite{BDF} bounds each fragment perimeter on the sphere of
radius \(r\) below by \(4\pi r^2\sin^2a\).
Sum over labels, divide by two and integrate in \(r\).
By coarea the result is at most the interface measure of the ball.
Thus \(\Theta(\mb c)\geq4\sin^2a>2.38\).

For the last inequality write \(2a=\pi/2+t\), so that
\(\cos t-t=\pi/4\) and \(0<t<\pi/2\). At \(s=0.192\) we have
\[
 1-s^2/2-s>11/14>\pi/4,\qquad s-s^3/6>0.19 .
\]
Thus \(t>s\) and \(4\sin^2a=2(1+\sin t)>2.38\).

\paragraph{The grid vertex.}
For every grid vertex and box center \(\mb z\) put
\[
 w_{\mb z}(\mb y)=(1-2|\mb y-\mb z|^2)_+ .
\]
The sum of these functions is at most one. Indeed, if \(k>0\)
terms are positive, their centers have pairwise distances at
least one, so
\[
 \sum_{i=1}^k|\mb y-\mb z_i|^2
 \geq\frac1k\sum_{i<j}|\mb z_i-\mb z_j|^2\geq(k-1)/2 .
\]
Monotonicity gives
\[
 \int w_{\mb z}\dd\mu
 =4\int_0^{1/\sqrt2} r\mu(B_r(\mb z))\dd r
 \geq\frac{\omega_3}{5\sqrt2}\Theta(\mb z).
\]
The grid vertices form one orbit. The box group permutes the
dominoes transitively, and an odd permutation in \eqref{eq:parity}
with positive transverse signs exchanges the endpoints of the
first domino. The box centers likewise form one orbit. A period
contains eight points of each kind. Integrate the sum of the
weights over a period and use \(\cI(\cE)=4P(E)\) and \(P(E)\le P(C)\).
We obtain
\begin{equation}\label{eq:vertexupper}
 \Theta(\mb0)+\Theta(\mb c)
 \leq\frac{5\sqrt2}{2\omega_3}P(C)
 =\frac{15\sqrt2+70\sqrt3}{8\pi}<5.67 .
\end{equation}
Here \(\sqrt2<1.4143\), \(\sqrt3<1.7321\) and \(\pi>3.141\)
suffice. In particular \(\Theta(\mb0)<3.29\). We next show that
a vanishing fraction of end area would require density at least
\(\sqrt{11}\).

\subsection{Spherical slices near the end}\label{app:slices}

Write \(\mb y=(t,\mb y')\), where \(t=y_1\), and set
\(H=\{t>0\}\) and \(\Pi=\partial H\). We work in \(B_R(\mb0)\)
with \(R<1/2\). Let \(F\) be the common reduced boundary of
the chambers at \(\pm\mb e_1/2\). These chambers lie on opposite
sides of the mirror wall \(\Pi\), so \(F\) lies in \(\Pi\).

Almost every point of the wall has a single trace label from
above. The trace from below is its reflection. Thus the wall
contributes one unit of interface area per unit area wherever
reflection changes the label, and zero elsewhere. Put
\[
 \beta_{\mb p}=\begin{cases}0&p_1=0,\\1&p_1\ne0,\end{cases}
 \qquad
 \beta(\mb y)=\beta_{\mb p}\quad\text{in chamber }E_{\mb p}.
\]
The upper trace of \(\beta\) is the density of \(\mu\) on the
wall with respect to wall area. The upper trace of \(\chi_E\)
is \(\chi_F\). Both statements follow by pasting the two
half-space partitions along the wall
\cite[Theorems~3.77 and~3.84]{AFP}.

In \(H\) the eight boxes abutting the grid vertex give the
following four orbits of possible labels under sign changes and
cyclic permutations of the last three coordinates. They are
obtained from Table~\ref{tab:dom} by reflecting the sites in
the last three coordinate planes.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Representative site \(\mb p\) & Orbit size & Wall contribution \(\beta_{\mb p}\)\\
\midrule
\((1/2,0,0,0)^T\) & 1 & 1\\
\((0,1/2,0,1)^T\) & 12 & 0\\
\((1,1/2,1,0)^T\) & 12 & 1\\
\((1/2,1,1,1)^T\) & 8 & 1\\
\bottomrule
\end{tabular}
\end{center}

Consider the two-spheres in the upper half-ball given by
\[
 (t,r\boldsymbol\omega),\qquad
 \boldsymbol\omega\in S^2,\quad t,r>0,\quad t^2+r^2<R^2 .
\]
For almost every \((t,r)\) we obtain a partition of the unit
sphere into sets of finite perimeter by slicing first by the
hyperplane \(y_1=t\) and then by the sphere of radius \(r\)
\cite[Ch.~18]{Maggi}, \cite[Theorem~3.7]{CPS}.
The labels in each orbit occupy equal areas. Thus only the
reference label \(\mb e_1/2\) can occupy more than an eighth
of a sphere. The next estimate shows how much boundary length
the other labels require.

\begin{lemma}\label{lem:slice}
On the unit sphere count each interface once, with weight two
if its labels have the same wall contribution and \(\sqrt3\)
otherwise. The resulting length \(\ell(t,r)\) satisfies
\begin{equation}\label{eq:slicelength}
 \ell(t,r)\geq
 \int_{S^2}\bigl(\sqrt{11}-(\sqrt{11}-1)\chi_E-\beta\bigr)
                  (t,r\boldsymbol\omega)\dd\cH^2(\boldsymbol\omega)
\end{equation}
for almost every \((t,r)\) as above.
\end{lemma}

\begin{proof}
Write \(D_{\mb p}\) for the part of the unit sphere carrying
label \(\mb p\). If its area fraction \(d=|D_{\mb p}|/(4\pi)\)
is at most \(1/k\), spherical isoperimetry gives
\[
 P_{S^2}(D_{\mb p})\geq4\pi\sqrt{d(1-d)}
                  \geq\sqrt{k-1}\,|D_{\mb p}|,
\]
where \(P_{S^2}\) is perimeter measured in the sphere.

We divide the labels into two classes according to
\(\beta_{\mb p}\). Give one class coefficient \(1\) and the
other \(\sqrt3-1\). In either assignment the sum of the two
coefficients at an interface is at most its weight. Hence
\(\ell(t,r)\) bounds the sum of the individual perimeters
multiplied by their coefficients.

Suppose first that the class with \(\beta_{\mb p}=0\) occupies
at least half the sphere. Give it coefficient \(1\). Each of
its twelve labels contributes at least \(\sqrt{11}\) times
its area. In the other class, apart from the reference site,
each label occupies at most \(1/16\) of the sphere and contributes
at least \((\sqrt3-1)\sqrt{15}>\sqrt{11}-1\) times its area.

Otherwise give the class with \(\beta_{\mb p}=0\) coefficient
\(\sqrt3-1\). Each of its labels occupies at most \(1/24\) of
the sphere and contributes at least
\((\sqrt3-1)\sqrt{23}>\sqrt{11}\) times its area. In the other
class, apart from the reference site, the factor is at least
\(\sqrt7>\sqrt{11}-1\).

The integrand in \eqref{eq:slicelength} vanishes at the
reference label. These estimates account for all other labels.
\end{proof}

\subsection{Comparison across the mirror wall}\label{app:strip}

We remove a thin strip along the wall and compare the area
removed with the change in area on the wall and in the rest of
the partition. Only interfaces between labels with different
values of \(\beta\) can change the wall contribution. This
accounts for the two weights in Lemma~\ref{lem:slice}.

Let \(\psi\) be a nonnegative smooth function with compact
support in \((0,R)\) and set \(\varphi(r)=r\psi(r)\). We use
radial functions on the ambient space and on the wall, taking
the distance to the origin in each case. We claim that
\begin{equation}\label{eq:wallcompare}
 \sqrt{11}\int_\Pi\psi\dA
 \leq -2\int_H\diver_T(\varphi\mb e_1)\dd\mu
       +\int_\Pi\psi\dd\mu+(\sqrt{11}-1)\int_F\psi\dA .
\end{equation}

\begin{proof}
For small \(s>0\) pull back the partition in \(H\) by
\[
 \Psi_s(t,\mb y')=(t+s\varphi(|\mb y|),\mb y')
\]
and reflect the result across \(\Pi\), reflecting the labels as
well. The map takes \(H\) onto the region above the graph
\(t=s\varphi(|\mb y'|)\). The strip removed is
\[
 U_s=\{(t,\mb y'):0<t<s\varphi(|\mb y'|)\}.
\]

\emph{Admissibility.}
The stabilizer of the grid vertex preserves the axis of its
two nearest sites \(\pm\mb e_1/2\). The construction respects
this stabilizer, so it can be copied to all image balls.
Balls at distinct grid vertices are disjoint.

Fix \(s\). Multiply the displacement in \(H\) by
\(\eta(t/\epsilon)\), where \(\eta\) is smooth, nondecreasing,
zero near zero and one on \([1,\infty)\). The derivative of
the first coordinate in \(t\) is
\[
 1+s\varphi'(|\mb y|)\frac{t}{|\mb y|}\eta(t/\epsilon)
    +\frac{s}{\epsilon}\varphi(|\mb y|)\eta'(t/\epsilon)
 \geq 1-s\|\varphi'\|_\infty>0 .
\]
Reflection and replication give a smooth equivariant
diffeomorphism equal to the identity near the wall in each
ball. For each \(\epsilon>0\) it and its inverse are Lipschitz
by periodicity. Pullback preserves \(\cA\) and acts continuously
in \(L^1\), so it preserves the closure. In each ball the labels
differ from the proposed comparison only in a layer of thickness
\(2\epsilon\). Only finitely many balls meet the fixed support
box of the reference chamber. Letting \(\epsilon\downarrow0\)
proves admissibility. No uniform bound on the distortion or
perimeter of these approximations is needed.

\emph{Change of perimeter.}
Write \(\beta_s(\mb y')\) for the trace of \(\beta\) from above
the graph \(t=s\varphi(|\mb y'|)\), including \(s=0\).
For almost every \(s>0\) the part of this graph in \(H\)
has zero \(\mu\)-measure, since these parts are disjoint.
Use such \(s\) below. The formula for \(\Psi_s\) extends to a
smooth bi-Lipschitz map across the wall. The pullback therefore
has locally finite perimeter up to the wall. The map takes the
upper side of the wall to the upper side of the graph, so the
new trace on the wall is the old upper trace on the
graph at the same \(\mb y'\). Pasting across the wall gives
the new contribution \(\beta_s\) per unit area of the wall
\cite[Theorem~3.84]{AFP}.

All image balls have the same change of area, and the map is
the identity near their boundaries. By minimality and the area
formula on the two half-balls,
\[
 0\leq 2\int_{H\setminus U_s}(J_T\Psi_s^{-1}-1)\dd\mu
      -2\mu(U_s)+\int_\Pi(\beta_s-\beta_0)\dA .
\]
The first derivative of the inverse tangential Jacobian at
zero is \(-\diver_T(\varphi\mb e_1)\), uniformly in the point
and plane. Since \(\mu(U_s)\to0\), we obtain
\begin{equation}\label{eq:strip}
 2\mu(U_s)-\int_\Pi(\beta_s-\beta_0)\dA
 \leq-2s\int_H\diver_T(\varphi\mb e_1)\dd\mu+o(s).
\end{equation}

\emph{Slicing the strip.}
On each interface choose the unit normal \(\nv\) pointing from
one label \(\mb p\) to the other label \(\mb q\).
Put \(\delta=\beta_{\mb q}-\beta_{\mb p}\) there. On almost every
vertical line the change of \(\beta\) is the sum of its jumps.
Integration by slicing \cite[Ch.~18]{Maggi} gives
\[
 \int_\Pi(\beta_s-\beta_0)\dA
    =D_1\beta(U_s)=\int_{U_s} \delta\nu_1\dd\mu .
\]
Here \(D_1\beta\) is the distributional derivative in the first
coordinate. For the chosen \(s\), the traces from the two sides
of the graph agree almost everywhere inside \(H\).

Project the strip by \(\mb y\mapsto(t,|\mb y'|)\). Its
two-dimensional Jacobian \(J\) on the interface is at most
\(\sqrt{1-\nu_1^2}\), since this is the length of the tangential
gradient of \(t\) and the other gradient has length at most one.
Cauchy--Schwarz gives
\[
 2-\delta\nu_1\geq\sqrt{4-\delta^2}\sqrt{1-\nu_1^2}
          \geq\sqrt{4-\delta^2}\,J .
\]
The factor \(\sqrt{4-\delta^2}\) is exactly the weight in
Lemma~\ref{lem:slice}. The left side of \eqref{eq:strip} is
\(\int_{U_s}(2-\delta\nu_1)\dd\mu\). Applying coarea to the
interfaces in the strip and then the lemma bounds it below by
\[
 \int_0^R\int_0^{s\varphi(r)}r\,\ell(t,r)\dd t\dd r
 \geq\int_{U_s}
 \frac{\sqrt{11}-(\sqrt{11}-1)\chi_E-\beta}{|\mb y'|}\dd\mb y .
\]
The factor \(r\) rescales lengths from the unit sphere.
The volume element in the last integral contains \(r^2\).

Divide by \(s\) and integrate first along vertical lines. The
thickness divided by \(s|\mb y'|\) is \(\psi(|\mb y'|)\).
As \(s\downarrow0\), the averages along almost every such line
tend to the upper traces by one-dimensional slicing. The resulting
integrands are bounded by \(\sqrt{11}\,\psi(|\mb y'|)\).
Dominated convergence and the trace identities for \(\chi_E\)
and \(\beta\) give
\eqref{eq:wallcompare}.
\end{proof}

\subsection{The density of the end}

It remains to estimate the variation in \eqref{eq:wallcompare}
by the interface area off the wall. Fix a smooth function
\(0\leq\psi\leq1\) with compact support in \((0,1)\). Apply
\eqref{eq:wallcompare} with \(\psi_\rho(r)=\psi(r/\rho)\)
and \(\varphi_\rho(r)=r\psi_\rho(r)\), where \(0<\rho<R\).
We claim that
\begin{equation}\label{eq:offwall}
 -2\int_H\diver_T(\varphi_\rho\mb e_1)\dd\mu
 \leq\int_{\R^4\setminus\Pi}\psi_\rho\dd\mu+o(\rho^3).
\end{equation}

\begin{proof}
Stationarity permits us to change the field in \(H\) while
keeping its values on \(\Pi\). Indeed, the difference vanishes on
the wall. Cutting it off in \(0<t<\epsilon\) and extending by zero
below the wall gives test fields with uniformly bounded derivatives.
Dominated convergence on \(H\) gives zero variation for the difference.

Write \(r=|\mb y|\) and \(\mb u=\mb y/r\). Replace the vertical
field by one tangent to the spheres about the grid vertex,
\[
 \mb v=\varphi_\rho(r)\nabla_{S^3}\log(1+u_1)
      =\varphi_\rho(r)\frac{\mb e_1-u_1\mb u}{1+u_1}.
\]
It equals \(\varphi_\rho\mb e_1\) on \(\Pi\). Suppose first that
\(T\) contains the radial direction. Its other two directions
span \(S=T\cap\mb u^\perp\). Since the spherical Hessian of \(u_1\)
is \(-u_1\) times the spherical metric,
\[
 -\diver_T\mb v
 =\psi_\rho(r)
  \left(\frac{2u_1}{1+u_1}
       +\frac{|\operatorname{proj}_S\mb e_1|^2}{(1+u_1)^2}\right)
 \leq\psi_\rho(r).
\]
Here the squared projection is at most \(1-u_1^2\).

For a general \(T\), rotate its normal into \(\mb u^\perp\) by
the smallest angle. The orthogonal projections onto the two
three-planes differ in operator norm by
\(|\operatorname{proj}_{T^\perp}\mb u|\).
The derivative of \(\mb v\) is bounded independently of \(\rho\).
Indeed the factor \(r\) in \(\varphi_\rho\) cancels the \(1/r\)
in angular differentiation, and \(r/\rho\leq1\) on the support.
Thus the error in the divergence estimate is bounded by a constant
depending only on \(\psi\) times this projection length.
On the annulus \(A_\rho=\{a\rho<r<b\rho\}\) containing the support,
with \(0<a<b<1\) fixed, \eqref{eq:monotone} gives
\[
 \int_{A_\rho}|\operatorname{proj}_{T^\perp}\mb u|^2\dd\mu
 \leq (b\rho)^3\left(
 \frac{\mu(B_{b\rho}(\mb0))}{(b\rho)^3}-
 \frac{\mu(B_{a\rho}(\mb0))}{(a\rho)^3}\right)=o(\rho^3).
\]
Since \(\mu(B_\rho(\mb0))/\rho^3\) stays bounded, Cauchy--Schwarz
gives an integrated error \(o(\rho^3)\). Reflection doubles the
integral over \(H\) and proves \eqref{eq:offwall}.
\end{proof}

\begin{samepage}
Combining \eqref{eq:wallcompare} and \eqref{eq:offwall} gives
\[
 \sqrt{11}\int_\Pi\psi_\rho\dA
 \leq\int\psi_\rho\dd\mu
   +(\sqrt{11}-1)\int_F\psi_\rho\dA+o(\rho^3).
\]
By the definition of density, integration in the radial variable
gives
\[
 \lim_{\rho\downarrow0}\rho^{-3}\int\psi_\rho\dd\mu
 =4\pi\Theta(\mb0)\int_0^1 t^2\psi(t)\dd t .
\]
On the wall the same identity holds for \(\cH^3\) with density
one. Bound the end integral above by
\(\cH^3(F\cap B_\rho(\mb0))\). First let \(\rho\downarrow0\)
for fixed \(\psi\), then let the cutoffs increase to one on
\((0,1)\). By the bound \(\Theta(\mb0)<3.29\) following
\eqref{eq:vertexupper},
\[
 \liminf_{\rho\downarrow0}
 \frac{\cH^3(F\cap B_\rho(\mb0))}{\omega_3\rho^3}
 \geq\frac{\sqrt{11}-\Theta(\mb0)}{\sqrt{11}-1}
 >\frac1{100}.
\]
Symmetry gives the assertion at every end and completes the proof
of Theorem~\ref{thm:persist}.\hfill\(\square\)
\end{samepage}

\section*{AI statement}
\begin{minipage}{.75\linewidth}\raggedright
This article was generated by ChatGPT Astra with prompting from Thomas Hales and Lark Song.
\end{minipage}

\end{document}